\documentclass[11pt,reqno]{amsart}

\usepackage[letterpaper,hmargin=1.02in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The Ball--Nayar--Tkocz conjecture on entropy norms},
  pdfauthor={Scott Duke Kominers},
  pdfsubject={Entropy norms and cross-section bodies},
  pdfkeywords={entropy norms, log-concavity, cross-section bodies}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\rmd}{\mathrm{d}}
\newcommand{\dd}{\,\rmd}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\unif}{\mathrm{unif}}

\newcommand{\bX}{\mathsf{X}}
\newcommand{\bu}{\mathsf{u}}
\newcommand{\bv}{\mathsf{v}}
\newcommand{\bx}{\mathsf{x}}

\title{The Ball--Nayar--Tkocz conjecture on entropy norms}
\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and a16z
  Frontier Research}
\email{kominers@fas.harvard.edu}
\date{December 12, 2026 $\cdot$ Preliminary Version}

\begin{document}

\begin{abstract}
Let $h_q$ denote R\'enyi differential entropy of order $q$.
For $\bX$ with a centrally symmetric log-concave density on $\R^n$,
we prove that $\bv\mapsto\exp h_q(\langle\bv,\bX\rangle)$, extended by
$0$ at the origin, is a norm for $0<q\le\infty$. At $q=1$ this settles
the Ball--Nayar--Tkocz entropy-norm conjecture. For finite $q$, the
triangle deficit of this norm dominates that of standard deviation, with
an optimal universal constant of order $q/(1+q)^3$. We also prove strict
convexity of $s$-cross-section bodies for centrally symmetric convex
bodies and $s>-1$, settling a conjecture of Gardner and Giannopoulos.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

Let $(Z,Y)$ have a centrally symmetric log-concave density on $\R^2$.
Ball, Nayar, and Tkocz~\cite{BNT} conjectured that
\begin{equation}
  \label{eq:bnt}
  e^{h(Z+Y)}\le e^{h(Z)}+e^{h(Y)},
\end{equation}
where $h$ denotes \emph{Shannon differential entropy}. We prove
\eqref{eq:bnt} and give a lower bound on its deficit by studying the
second variation of $e^{h(Z+tY)}$.

If $Z$ has density $p$, its Shannon entropy and its \emph{R\'enyi
differential entropy} of order $q$ are
\[
  h(Z)=-\int_{\R}p(z)\log p(z)\dd z,\qquad
  h_q(Z)=\frac{1}{1-q}\log\int_{\R}p(z)^q\dd z
  \quad(0<q<\infty,\ q\ne1).
\]
Set $h_1=h$ and $h_\infty(Z)=-\log\|p\|_\infty$, where
$\|p\|_\infty$ is the essential supremum of $p$. We use natural
logarithms and set $0\log0=0$.
The \emph{entropy exponential} $N_q(Z)=\exp h_q(Z)$, set to $0$ on
constants, satisfies $N_q(aZ+b)=|a|N_q(Z)$. For $Z$ uniform on an
interval, $N_q(Z)$ is its length.

For a random vector $\bX$ with a log-concave density on $\R^n$ and
$\bv\in\R^n$, put
\[
  N_{q,\bX}(\bv)=N_q(\langle\bv,\bX\rangle),\qquad
  \sigma_{\bX}(\bv)=\sqrt{\Var\langle\bv,\bX\rangle}.
\]
For $\bv\ne0$ the marginal density is log-concave and bounded with
exponential tails, so both quantities are finite and positive.
Translation preserves both. Thus we may take a \emph{centrally
symmetric} law to be \emph{even}, that is, symmetric about the origin.

For centrally symmetric $\bX$, Ball, Nayar, and
Tkocz~\cite[Theorem~1 and Conjecture~1]{BNT} proved
\begin{equation}
  \label{eq:power}
  N_{1,\bX}(\bu+\bv)^\kappa
  \le N_{1,\bX}(\bu)^\kappa+N_{1,\bX}(\bv)^\kappa
  \qquad(\bu,\bv\in\R^n)
\end{equation}
for $\kappa=1/5$ and conjectured that one can take $\kappa=1$.
Madiman, Melbourne, and Xu~\cite[Theorem~3.20 and Remark~3.21]{MMX}
outlined a proof for $\kappa\simeq0.2408$, and
the author~\cite[Theorem~1.1]{K} proved \eqref{eq:power} for
$\kappa=9/16$.

For $f:\R^n\to\R$, write
$\Delta_f(\bu,\bv)=f(\bu)+f(\bv)-f(\bu+\bv)$ for the \emph{triangle
deficit} of $f$.

\begin{theorem}
  \label{thm:main}
  Let $\bX$ have a centrally symmetric log-concave density on $\R^n$.
  Then $N_{q,\bX}$ is a norm for every $0<q\le\infty$.
  For $0<q<\infty$ there is a constant $c_q>0$ depending only on $q$
  such that
  \begin{equation}
    \label{eq:deficit}
    \Delta_{N_{q,\bX}}(\bu,\bv)
    \ge c_q\,\Delta_{\sigma_{\bX}}(\bu,\bv)
    \qquad(\bu,\bv\in\R^n).
  \end{equation}
  For finite $q$, equality in the triangle inequality holds precisely
  when $\bu=0$, $\bv=0$, or the two vectors are positive multiples of
  one another.
\end{theorem}

We call the norm $N_{q,\bX}$ in Theorem~\ref{thm:main} the
\emph{entropy norm} of order $q$.
The norm assertion at $q=1$ is equivalent to \eqref{eq:bnt}.
Indeed, for linearly independent $\bu,\bv$ we may take the two
projections as $Z,Y$ in \eqref{eq:bnt}, and the collinear case follows
by homogeneity. Conversely, applying the norm assertion to the
coordinate vectors in $\R^2$ gives \eqref{eq:bnt}.

In fact, \eqref{eq:deficit} gives strict inequality in \eqref{eq:bnt}
for a pair with a density on $\R^2$. Since $\bX$ has positive definite
covariance, $\sigma_{\bX}$ is an inner product norm. Its triangle
deficit vanishes precisely in the cases listed in
Theorem~\ref{thm:main}, and homogeneity gives equality in each of
those cases for $N_{q,\bX}$ as well.

For $1\le q\le\infty$ this proves the log-concave case of Madiman,
Melbourne, and Xu's norm conjecture~\cite[Conjecture~3.22]{MMX}.
Li~\cite[Conjecture~3.1]{Li} asked the norm question over the full
range $0\le q\le\infty$, where $N_0(Z)$ is the length of the support
of $Z$. We use the same projection notation $N_{0,\bX}$ for bounded
support. Li treated bounded symmetric convex support at $q=0$ and
proved subadditivity at $q=2$ for every log-concave
density~\cite[Theorems~3.1 and~3.3]{Li}. At $q=2$ we obtain
strictness and the deficit bound under central symmetry.

At $q=\infty$ we recover Ball's extension~\cite{Ball} of Busemann's
intersection-body theorem~\cite{Busemann}. For an even log-concave
density $F$, every marginal is maximal at $0$. Thus for unit $\bu$,
$N_{\infty,\bX}(\bu)$ is the reciprocal of the integral of $F$ over
the hyperplane $\bu^\perp$ through the origin. For the uniform law on
a square the unit balls at $q=0$ and $q=\infty$ are themselves squares.
Their flat sides rule out a positive deficit constant at either
endpoint (Section~\ref{sec:square}).

\subsection*{The best constant}

For $0<q<\infty$ let
\[
  C_q=\inf_{\bX,\bu,\bv}
  \frac{\Delta_{N_{q,\bX}}(\bu,\bv)}
       {\Delta_{\sigma_{\bX}}(\bu,\bv)},
\]
where $\bX$ ranges over the laws in Theorem~\ref{thm:main} in every
dimension and we omit pairs with vanishing denominator. Restricting
the infimum to uniform laws on centrally symmetric convex bodies in
$\R^n$, $n\ge2$, gives $C_{q,n}^{\unif}\ge C_q$.
For nonnegative $A,B$, we write $A\lesssim B$ or $B\gtrsim A$ if
$A\le cB$ for an absolute constant $c>0$, and $A\asymp B$ if
$A\lesssim B\lesssim A$.

\begin{theorem}
  \label{thm:optimal-order}
  For $0<q<\infty$,
  \[
    C_q\asymp C_{q,n}^{\unif}\asymp\frac{q}{(1+q)^3}
    \quad(n\ge3),\qquad
    C_{q,2}^{\unif}\asymp\frac{q}{(1+q)^2}.
  \]
  The estimates hold uniformly in $q$ and $n$. The best constant for
  the uniform law on $[-1,1]^2$ is $C_{q,2}^{\unif}$.
\end{theorem}

Although only two projections enter the definition of $C_q$, the
projection of a uniform law onto a plane weights each point by the
volume of its fiber. Already in dimension $3$, varying these volumes
gives ratios of order $q^{-2}$ as $q\to\infty$. For uniform laws in
the plane the best bound has order $q^{-1}$.

The planar norm assertion for uniform laws holds even without
symmetry (Section~\ref{sec:symmetry}). Under central symmetry
Theorem~\ref{thm:planar-constant} gives the exact constant. In particular,
\[
  C_{q,2}^{\unif}=\frac{2\sqrt3\,q}{(1+q)^2}
  \quad(q\ge1/2),\qquad
  C_{1,2}^{\unif}=\frac{\sqrt3}{2}.
\]

\subsection*{Cross-section bodies}

Let $\bX$ be uniform on a convex body $K\subset\R^n$, $n\ge2$.
Write $|K|$ for its volume. For unit $\bu$, let $A_{\bu}(z)$ be the
$(n-1)$-dimensional volume of
$K\cap\{\bx:\langle\bu,\bx\rangle=z\}$.
The \emph{$s$-cross-section body} $\mathcal C_s K$, $-1<s<\infty$,
has \emph{radial function} $\rho_{\mathcal C_s K}$ given by the
\emph{power mean} of order $s$ of the section volumes. More precisely,
for $T=A_{\bu}(\langle\bu,\bX\rangle)$ its radius in direction $\bu$
is $(\E T^s)^{1/s}$ for $s\ne0$ and $\exp(\E\log T)$ for $s=0$.

The projection $\langle\bu,\bX\rangle$ has density
$p_{\bu}=A_{\bu}/|K|$. Thus for $s\ne0$,
\begin{equation}
  \label{eq:cross-section-radius}
  \rho_{\mathcal C_s K}(\bu)
  =|K|\left(\int_{\R}p_{\bu}(z)^{1+s}\dd z\right)^{1/s}
  =\frac{|K|}{N_{1+s,\bX}(\bu)}.
\end{equation}
At $s=0$ the last equality follows by averaging
$\log A_{\bu}=\log |K|+\log p_{\bu}$ against $p_{\bu}$.
Homogeneity now gives
$\mathcal C_s K=|K|\{\bv:N_{1+s,\bX}(\bv)\le1\}$.

Gardner and Giannopoulos~\cite[Corollaries~5.3 and~5.8]{GG} proved
convexity at $s=1$ and gave simplex counterexamples in high dimensions
for each $s>1$. At the end of Section~5 of~\cite{GG} they conjectured
convexity for $s>-1$ under central symmetry.

\begin{theorem}
  \label{thm:cross-section-bodies}
  If $K$ is a centrally symmetric convex body in $\R^n$, $n\ge2$, then
  $\mathcal C_s K$ is strictly convex for every $-1<s<\infty$.
\end{theorem}

\begin{proof}
Since $K$ is centrally symmetric, $N_{1+s,\bX}$ is a strictly convex
norm by Theorem~\ref{thm:main}. By \eqref{eq:cross-section-radius},
$\mathcal C_s K$ is a dilate of its unit ball.
\end{proof}

Li~\cite[Definition~3.3]{Li} defines $\mathcal C_s(F)$ for a
probability density $F$ by replacing section volume with the integral
of $F$ over the section. This integral is already the marginal
density. Thus if $\bX$ has density $F$, the same calculation gives
$\mathcal C_s(F)=\{\bv:N_{1+s,\bX}(\bv)\le1\}$. This proves the
centrally symmetric log-concave case of Li's
Conjecture~3.4 for $-1<s<\infty$.

\subsection*{Proof overview}

To see the difficulty at $\kappa=1$, follow Ball, Nayar, and
Tkocz~\cite[Section~3.1]{BNT} and normalize the variables in
\eqref{eq:bnt} by setting $X_0=Z/N_1(Z)$ and $X_1=Y/N_1(Y)$.
Both have entropy~$0$. With $t=N_1(Y)/(N_1(Z)+N_1(Y))$,
\eqref{eq:power} for the two coordinate projections becomes
\[
  h((1-t)X_0+tX_1)
  \le\frac1\kappa\log\big((1-t)^\kappa+t^\kappa\big).
\]
For $0<\kappa<1$ the right side allows some increase in entropy
between the endpoints. Ball, Nayar, and Tkocz~\cite{BNT} bounded
this increase by estimating the first derivative near the endpoints
and bounding the entropy directly in the interior. The proof for
$\kappa=9/16$ in~\cite{K} sharpens the derivative estimate and uses
Gibbs's inequality in the interior. For $t\le1/2$ both bounds depend
on $h(X_0)-h_\infty(X_0)$, so one can choose where to switch between
them separately for each value of this gap. Even with the optimal
choice, the largest exponent obtainable from these two bounds is
less than $0.56307$~\cite[Proposition~6.1]{K}.

At $\kappa=1$ the right side vanishes identically. We prove that
$t\mapsto N_1((1-t)X_0+tX_1)$ is convex, so it is bounded above by
its common endpoint value~$1$. The entropy itself can fail to be
convex even for a Gaussian pair (Section~\ref{sec:entropy-segment}).

More generally, by homogeneity, \eqref{eq:deficit} is equivalent to
convexity of $N_{q,\bX}-c_q\sigma_{\bX}$. Along a line of projections
$Z+tY$ we write
\[
  \N_q(t)=N_q(Z+tY),\qquad \sigma(t)=\sqrt{\Var(Z+tY)}.
\]
Take $q=1$ and assume for now that $(Z,Y)$ is even and smooth as in
Section~\ref{sec:second-variation}. Write $p=e^{-\phi}$ for the density
of $Z$. We use the \emph{conditional mean} of $Y$ given $Z=z$ and the
\emph{unnormalized centered second moment}
\[
  m(z)=\E[Y\mid Z=z],\qquad M(z)=p(z)\Var(Y\mid Z=z).
\]
Subscripts on $\E$, $\Var$, and $\Cov$ specify the probability density
or measure used for averaging. The first derivative estimated
in~\cite{BNT,K} is
\[
  \left.\frac{\rmd}{\rmd t}h(Z+tY)\right|_{t=0}
  =-\int_{\R}mp'=\E_p m';
\]
this same derivative enters the second variation of $\N_1$ with a
favorable sign. By Lemma~\ref{lem:variation},
\begin{equation}
  \label{eq:shannon-variation}
  \frac{\N_1''(0)}{\N_1(0)}
  =\int_{\R}M\phi''-\E_p[(m')^2]+(\E_p m')^2
  =\int_{\R}M\phi''-\Var_p(m').
\end{equation}
Differentiating the exponential adds the square of the first
derivative of entropy. This cancels the contribution of the average
slope of $m$, leaving only the variation in slope from section to
section. Indeed, conditional on $Z=z$, the projection $Z+tY$ has
mean $z+tm(z)$. If $m(z)=cz$, all these means scale by the same
factor $1+ct$ and $\Var_p(m')=0$.

The key step is to use joint log-concavity to bound the variation
in slope \emph{across} sections by the spread \emph{within}
sections, weighted by the curvature $\phi''$ of $-\log p$.

For $r>0$ the \emph{secant slope} $k(r)=m(r)/r$ is the average of
$m'$ on $[-r,r]$ by oddness of $m$. Thus $d(r)=m'(r)-k(r)$ measures
the deviation from this average. It is also the slope at $r$ of the
conditional mean after the \emph{shear} $Y\mapsto Y-k(r)Z$ that centers
the section at $r$. To bound $\Var_p(m')$ in terms of $d$ and then
$d$ in terms of $M'$, we use the same \emph{average logarithmic drop}
\begin{equation}
  \label{eq:average-drop}
  L(r)=\frac1r\int_0^r\log\frac{p(s)}{p(r)}\dd s
  =\frac1r\int_0^r s\phi'(s)\dd s.
\end{equation}
In Section~\ref{sec:variance} we express $p$ as a mixture of uniform
densities on centered intervals. In Section~\ref{sec:parallel-sections}
we compare parallel sections after a shear. These arguments give,
respectively,
\begin{equation}
  \label{eq:matching}
  \Var_p(m')\le2\int_0^\infty p\,\frac{\phi'}{L'}\,d^2\dd r,
  \qquad
  d^2\le L'\frac{-M'}p\quad(r>0).
\end{equation}
The two estimates match exactly. Substituting the second into the
first cancels $L'$, and since $\phi'M'$ is even, integration by parts
gives
\[
  \Var_p(m')\le-2\int_0^\infty\phi'M'\dd r
  =-\int_{\R}\phi'M'=\int_{\R}M\phi''.
\]
The same cancellation works at every finite positive order $q$.
In the variance bound we average against a density proportional to
$p^q$, while the pointwise estimate for $d^2$ is unchanged.

Sections~\ref{sec:second-variation}--\ref{sec:triangle-inequality}
give the full proof of Theorem~\ref{thm:main} and hence of
Theorem~\ref{thm:cross-section-bodies}. Retaining a remainder in the
second estimate of \eqref{eq:matching} gives a positive deficit
constant. Sections~\ref{sec:sharp-lower-bound} and~\ref{sec:sharpness}
determine the optimal order of $C_q$. Section~\ref{sec:planar} gives
the exact constant for centrally symmetric planar uniform laws
(Theorem~\ref{thm:planar-constant}). We conclude with examples and
open questions in Sections~\ref{sec:symmetry} and~\ref{sec:questions}.

\section{The second variation}
\label{sec:second-variation}

We first work with a class of pairs for which we can differentiate
the entropy integrals directly. Call a pair \emph{regularized} if it
is the sum of a compactly supported even log-concave pair and an
independent nondegenerate centered Gaussian. The first summand may be
supported on a line or at a point, in which case we take its density
on its linear span. Invertible linear transformations preserve this
class. In particular, if $(Z,Y)$ is regularized, so is $(Z+tY,Y)$
for all $t$. We remove the regularization in
Section~\ref{sec:curvature-criterion}.

A nonnegative function $F$ is \emph{log-concave} if $\log F$ is
concave, with $\log0=-\infty$. We use the upper semicontinuous
representatives of log-concave densities. By Pr\'ekopa's
theorem~\cite{Prekopa}, integrating a log-concave function over some
of its variables preserves log-concavity. In particular, convolution
preserves log-concavity, even when we integrate over the linear span
of the first summand. Thus a regularized pair $(Z,Y)$ has a
log-concave density $F$ satisfying $F(z,y)=F(-z,-y)$.

We call $F(z,\cdot)$ the \emph{section} at $z$ and $F(0,\cdot)$ the
\emph{central section}. In the notation of the proof overview, the
mass, first moment, and centered second moment of the section at $z$
are
\[
  \begin{aligned}
    p(z)     &=\int_{\R}F(z,y)\dd y,\\
    p(z)m(z) &=\int_{\R}yF(z,y)\dd y,\\
    M(z)     &=\int_{\R}(y-m(z))^2F(z,y)\dd y.
  \end{aligned}
\]
The mass $p(z)$ is positive, so the \emph{conditional variance} of
$Y$ given $Z=z$ is $v(z)=M(z)/p(z)$. We measure the rates of decrease
of $p$ and $M$ relative to the mass of the section by
\[
  a=-p'/p,\qquad B=-M'/p.
\]
The functions $p,v,M$ are even and $m,a,B$ are odd. By Pr\'ekopa's
theorem $p$ is log-concave, so $a=\phi'$ is nondecreasing. In fact
$a(r)>0$ for $r>0$. Otherwise $p$ would be constant on $[0,r]$,
hence everywhere by real analyticity, since $p$ is the Gaussian
convolution of a compactly supported law.

For $0<q<\infty$ we average with respect to the probability density
\[
  w=\frac{p^q}{\int_{\R}p^q}.
\]
Unless otherwise indicated, integrals without limits are over $\R$.

\begin{lemma}
  \label{lem:variation}
  For every regularized pair $(Z,Y)$ and every $0<q<\infty$,
  \begin{equation}
    \label{eq:variation}
    \frac{\N_q''(0)}{q\N_q(0)}=\E_w[aB]-\Var_w(m').
  \end{equation}
\end{lemma}

\begin{proof}
Use subscripts $t$ for the section quantities of $(Z+tY,Y)$.
A dot denotes differentiation with respect to $t$ at $t=0$.
Primes on section quantities denote differentiation in $z$. We
justify the differentiations at the end of the proof.

The density $F_t(z,y)=F(z-ty,y)$ of $(Z+tY,Y)$ satisfies
$\partial_tF_t=-y\partial_zF_t$. Integrating this identity first
against $1$ and then against $y$, and using the quotient rule for
$m_t$, gives
\begin{equation}
  \label{eq:motion}
  \dot p=-(pm)',\qquad
  \left.\partial_t(p_tm_t)\right|_{t=0}=-(M+pm^2)',\qquad
  \dot m=B-mm',
\end{equation}
where $\int y^2F(z,y)\dd y=M(z)+p(z)m(z)^2$.
Put $\omega_t=p_t^q$, $I_t=\int\omega_t$ and
$J_t=\int\omega_t m_t'$, suppressing the subscript at $t=0$. Then
\[
  \dot\omega=-m\omega'-q\omega m',\qquad
  \dot I=-\int m\omega'-qJ=(1-q)J,
\]
by integration by parts. For $q\ne1$ this gives
$(\log\N_q)'(0)=J/I$. At $q=1$ we obtain the same formula by
differentiating the entropy directly,
\[
  -\int\dot p\log p=-\int mp'=\int pm'.
\]
Applying the same calculation to $(Z+tY,Y)$ gives
$(\log\N_q)'(t)=J_t/I_t$.

Differentiating the numerator, integrating by parts, and substituting
\eqref{eq:motion}, we obtain
\begin{equation}
  \label{eq:derivative-of-j}
  \begin{aligned}
    \dot J
    &=\int\big(\dot\omega\,m'+\omega(\dot m)'\big)\\
    &=\int\big(\dot\omega\,m'-\omega'\dot m\big)\\
    &=-q\int\omega(m')^2-\int\omega'B\\
    &=qI\,\E_w\big[aB-(m')^2\big].
  \end{aligned}
\end{equation}
The terms in $m\omega'm'$ cancel in the third line. By the quotient
rule and $\dot I=(1-q)J$, we have
\begin{equation}
  \label{eq:quotient}
  \frac{\N_q''(0)}{\N_q(0)}
  =\frac{\dot J}{I}-\frac{J\dot I}{I^2}+\frac{J^2}{I^2}
  =\frac{\dot J}{I}+q\left(\frac JI\right)^2.
\end{equation}
Now \eqref{eq:derivative-of-j} and $J/I=\E_w m'$ give
\eqref{eq:variation}. At $q=1$,
$\E_p[aB]=-\int aM'=\int\phi''M$ gives
\eqref{eq:shannon-variation}.

\emph{Justification of the differentiations.}
Write $(Z,Y)=(Z_0,Y_0)+(G_1,G_2)$ as in the definition of
regularization. On any compact $t$-interval the density $F_t$ is a
mixture of Gaussians with bounded centers and covariance eigenvalues
bounded above and away from $0$. It has a uniform Gaussian upper
bound. In the next estimates $C$ may depend on the pair and the
interval. Differentiating the Gaussian components gives, for
nonnegative integers $i,j$ with $i+j\le2$,
\[
  |\partial_z^i\partial_t^j F_t(z,y)|
  \le C(1+|z|+|y|)^{i+2j}F_t(z,y).
\]
To divide the resulting moment bounds by $p_t$, condition on
$(Z_0,Y_0)$ and $Z+tY=z$. The conditional law of $Y$ is Gaussian
with bounded variance and mean
\[
  Y_0+\frac{\Cov(G_2,G_1+tG_2)}{\Var(G_1+tG_2)}
  (z-Z_0-tY_0).
\]
The coefficient is uniformly bounded. Thus for
$P_{k,t}(z)=\int_{\R}y^kF_t(z,y)\dd y$, $k=0,1,2$,
\[
  |\partial_z^i\partial_t^jP_{k,t}(z)|
  \le C(1+|z|)^{k+i+2j}p_t(z)\qquad(i+j\le2).
\]
In particular $m_t$, $v_t$ and their derivatives through order $2$
grow at most polynomially, as does $-\partial_z\log p_t$. The
Gaussian mixture also gives $|\log p_t(z)|\le C(1+z^2)$. Even for
$q<1$, writing $\partial_t(p_t^q)=qp_t^q(\partial_t p_t/p_t)$ shows
that the differentiated integrands have Gaussian decay. The same
estimates make all boundary terms vanish.
\end{proof}

\section{A variance bound for the conditional mean}
\label{sec:variance}

To bound $\Var_w(m')$ in \eqref{eq:variation}, we use only the
marginal density $p$ and the odd function $m$. As in the proof
overview, $k(r)=m(r)/r$ is the secant slope and $d(r)=m'(r)-k(r)$
measures the deviation of $m'$ from $k$. By \eqref{eq:average-drop},
$L(r)$ is the average of $sa(s)$ on $[0,r]$. Since $a$ is
nondecreasing, for $r>0$ we have
\begin{equation}
  \label{eq:drop-identities}
  (rL)'=ra,\qquad L'=a-L/r,\qquad
  0<L\le ra/2,\qquad L'\ge a/2>0.
\end{equation}

\begin{lemma}
  \label{lem:weighted-variance}
  Let $p$ be a smooth, positive, even log-concave probability density
  on $\R$ such that $a=-p'/p$ is positive on $(0,\infty)$ and has at
  most polynomial growth. Let $m$ be smooth and odd, with $m,m'$ of
  at most polynomial growth. For every $0<q<\infty$ we have
  \begin{equation}
    \label{eq:weighted-variance}
    \Var_w(m')\le2\int_0^\infty w\,\frac{a}{L'}\,d^2\dd r.
  \end{equation}
  Equality holds exactly when $m(r)=r(\alpha+\beta L(r))$ for $r>0$,
  with $\alpha,\beta\in\R$.
\end{lemma}

\begin{proof}
We separate the variation of $m'$ on each centered interval from
the variation of its averages over these intervals. For this we use
the symmetric case of Khintchine's representation~\cite{Khintchine}.
The density $w$ is a mixture of uniform densities on $[-r,r]$.
The \emph{mixing law} $\nu$ on $(0,\infty)$ is given by
\[
  \dd\nu(r)=-2rw'(r)\dd r,\qquad
  w(z)=\int_{|z|}^\infty\frac{1}{2r}\dd\nu(r).
\]
The second identity follows by integrating $-w'$. Integrating both
sides over $z$ shows that $\nu$ has mass $1$.

On $[-r,r]$ the average of $m'$ is $k(r)$. Differentiating
$m(r)=rk(r)$ gives $d=rk'$, with $k(0)=m'(0)$ and $d(0)=0$ by
continuity. To compute the variance on this interval, observe that
\[
  m'(s)^2-d(s)^2
  =2k(s)m'(s)-k(s)^2
  =\frac{\rmd}{\rmd s}\big(sk(s)^2\big).
\]
Integrating from $0$ to $r$ and dividing by $r$ gives $k(r)^2$ on
the right. Since $m'$ is even, its variance on $[-r,r]$ is therefore
the average of $d^2$ on $[0,r]$. The law of total variance gives
\begin{equation}
  \label{eq:total-variance}
  \Var_w(m')=2\int_0^\infty wd^2\dd r+\Var_\nu(k).
\end{equation}

It remains to bound the variance of the secant slopes by an integral
of $(k')^2$. Since $d=rk'$ and $a-L'=L/r$, the bound we need in
\eqref{eq:weighted-variance} is precisely
\[
  \Var_\nu(k)\le\int_0^\infty\frac{2rwL}{L'}(k')^2\dd r.
\]
For related weighted variance inequalities see
Cacoullos~\cite{Cacoullos} and Klaassen~\cite{Klaassen}.

The denominator $L'$ suggests trying $k=L$, for which the integrand
reduces to $2rwL\,L'$. To integrate by parts, use $(rL)'=ra$ and
$w'=-qaw$ to obtain
\[
  (2rwL)'=2rw'L+2wra=2rw'(L-1/q).
\]
Since $rwL$ vanishes at both endpoints and $\dd\nu=-2rw'\dd r$,
the function $L_q=L-1/q$ has mean $0$ under $\nu$, and
\begin{equation}
  \label{eq:tail-identity}
  T_q(r):=\int_r^\infty L_q(s)\dd\nu(s)=2rw(r)L(r).
\end{equation}
Thus $\int_0^\infty T_qL'\dd r=\int_0^\infty LL_q\dd\nu=\Var_\nu(L)$,
so $L$ gives equality.

For general $k$, subtract a constant so that we can factor out $L_q$.
Indeed, $L$ increases from $0$ to $\infty$ since $L'\ge a/2$ and
$\int_0^\infty a=\infty$. Hence $L_q$ has a unique simple zero $r_q$.
Taking $k_*=k(r_q)$, we can write $k-k_*=L_q\psi$ with $\psi$ smooth.
Squaring $k'=L'\psi+L_q\psi'$ gives
\[
  (k')^2=L'(L_q\psi^2)'+L_q^2(\psi')^2.
\]
Multiplication by $T_q/L'$ and integration by parts now yield
\[
  \int_0^\infty\frac{T_q}{L'}(k')^2\dd r
  =\int_0^\infty(k-k_*)^2\dd\nu
   +\int_0^\infty\frac{T_q}{L'}L_q^2(\psi')^2\dd r,
\]
since $-T_q'\dd r=L_q\dd\nu$. At $r=0$, $k$ extends smoothly by
oddness of $m$, and $T_q/L'\le2r^2w$ by \eqref{eq:drop-identities}.
As $r\to\infty$, $w$ decays at least exponentially while $L_q$ and
$\psi$ grow at most polynomially. These bounds justify the integration
by parts.

The first term on the right is $\Var_\nu(k)+(\E_\nu k-k_*)^2$.
Substituting \eqref{eq:tail-identity} and $d=rk'$ on the left and
using \eqref{eq:total-variance}, we obtain
\begin{equation}
  \label{eq:variance-remainder}
  2\int_0^\infty w\frac{a}{L'}d^2\dd r-\Var_w(m')
  =(\E_\nu k-k_*)^2
   +\int_0^\infty\frac{T_q}{L'}L_q^2(\psi')^2\dd r.
\end{equation}
By \eqref{eq:variance-remainder}, equality in
\eqref{eq:weighted-variance} forces $\psi$ to be constant on each
side of $r_q$, hence everywhere by continuity. Conversely, if $\psi$
is constant, then $\E_\nu k=k_*$ since $\E_\nu L_q=0$. This proves
both assertions.
\end{proof}

\section{Comparing parallel sections}
\label{sec:parallel-sections}

We return to a regularized pair $(Z,Y)$ and use the log-concavity of
its joint density. Fix $r>0$ and suppress the argument $r$ in
$a,B,v,d,L,L'$. Write $x=\log(p(0)/p(r))$ for the \emph{logarithmic
drop} from $0$ to $r$. The function $s\mapsto\log(p(s)/p(r))$ is
concave on $[0,r]$ and decreases from $x$ to $0$. Comparing its
average with its chord and its maximum gives
\begin{equation}
  \label{eq:drop-comparison}
  x/2\le L\le x.
\end{equation}

\begin{proposition}
  \label{prop:local}
  For every regularized pair and every $r>0$,
  \begin{equation}
    \label{eq:local}
    B\ge\frac{d^2}{L'}+\frac{(x-3/2)_+}{r}\,v,
  \end{equation}
  where $s_+=\max(s,0)$ denotes the positive part of $s$.
\end{proposition}

Multiplying the first term on the right by $2wa$ and integrating over
$r>0$ gives the bound for $\Var_w(m')$ in
Lemma~\ref{lem:weighted-variance}. The second term is positive where
$p(r)<e^{-3/2}p(0)$.

\subsection{Choosing a shear}

Since $L'>0$, the expression $B-d^2/L'$ is the minimum of
$B-2bd+L'b^2$ over $b\in\R$. To obtain the linear term in $d$, we
make $b$ the mean of the section at $r$ and differentiate its
uncentered second moment.

Indeed, the shear $Y\mapsto Y-\gamma Z$ leaves $p$ and $M$ unchanged
and subtracts $\gamma$ from both $m'(r)$ and $m(r)/r$. Thus it
preserves $B$ and $d$. Take $\gamma=(m(r)-b)/r$. The new conditional
mean $\widetilde m(z)=m(z)-\gamma z$ satisfies $\widetilde m(r)=b$
and $\widetilde m'(r)=d+b/r$. Hence for
\[
  S_\gamma(z)=\int_{\R}(y-\gamma z)^2F(z,y)\dd y
  =M(z)+p(z)\widetilde m(z)^2
\]
we have $S_\gamma'=M'+p'\widetilde m^2+2p\widetilde m\widetilde m'$
with $\gamma$ fixed. Substituting at $r$ and moving the term arising
from $b/r$ to the left gives
\begin{equation}
  \label{eq:shear-quadratic}
  Q_r(b):=2b^2-\frac{rS_\gamma'(r)}{p(r)}
  =r\big(B-2bd+ab^2\big).
\end{equation}
Since $ra-L=rL'$, we obtain
\begin{equation}
  \label{eq:shear-minimum}
  \min_{b\in\R}\big\{Q_r(b)-Lb^2\big\}
  =r\min_{b\in\R}\big\{B-2bd+L'b^2\big\}
  =r\left(B-\frac{d^2}{L'}\right).
\end{equation}
It therefore suffices to bound $Q_r(b)-Lb^2$ uniformly in $b$.
We prove two estimates,
\begin{equation}
  \label{eq:shear-bounds}
  Q_r(b)\ge2(1-e^{-L})b^2,\qquad
  Q_r(b)\ge xb^2+(x-3/2)v.
\end{equation}
The first estimate uses all the sections between $-r$ and $r$.
It suffices near the origin, where $2(1-e^{-L})$ is asymptotic to
$2L$, but this coefficient never exceeds $2$. The second estimate
compares the section at $r$ with the central section alone. Its
coefficient $x$ is at least $L$ and it leaves a positive remainder
for $x>3/2$.

\subsection{The central section}
\label{sec:central-section}

Central symmetry pairs the sections at $z$ and $-z$, but either
section may be asymmetric. To use log-concavity at their midpoint,
we balance the second moments on the two sides of a suitably chosen
point. For an even log-concave density $G$ in the plane and
$z,t\in\R$, define the \emph{one-sided second moments}
\[
  H_\pm(z,t)=\int_{\R}(\pm y+t)_+^2G(z,y)\dd y.
\]
Both functions are log-concave in $(z,t)$ by Pr\'ekopa's theorem,
since $(\pm y+t)_+^2$ is log-concave on the half-plane where it is
positive and vanishes elsewhere. To apply the integrable form of the
theorem, first restrict $t$ to a bounded interval. The integral over
this interval and the plane is finite since $G$ has finite second
moments. Symmetry gives $H_+(-z,t)=H_-(z,t)$.

\begin{lemma}
  \label{lem:central-moment}
  Let $G$ be an even log-concave density on $\R^2$ with finite second
  moment on each vertical line. Its unnormalized centered second moment
  \[
    M_G(z)=\min_{s\in\R}\int_{\R}(y+s)^2G(z,y)\dd y
  \]
  is maximal at $z=0$.
\end{lemma}

\begin{proof}
If the section has mass $0$, then $M_G(z)=0$. Otherwise choose $s$ so
that $H_+(z,s)=H_-(z,-s)$. Such a choice is possible by continuity,
since one term increases from $0$ to $\infty$ and the other decreases
from $\infty$ to $0$. Their sum is the second moment about $-s$. Thus
\[
  M_G(z)\le2\sqrt{H_+(z,s)H_+(-z,-s)}
  \le2H_+(0,0)=M_G(0).
\]
The inequality in the middle is log-concavity at the midpoint. The
last equality uses the symmetry of $G(0,\cdot)$.
\end{proof}

\subsection{Moving an interval across the origin}

Averaging over $[t-r,t+r]$ lets us apply
Lemma~\ref{lem:central-moment} at $t=0$ and recover the desired
derivative at $r$ from the endpoints. More precisely, let $U_r$ be
uniform on $[-r,r]$ and independent of $(Z,Y)$. The law of
$(Z+U_r,Y-\gamma Z)$ is even and log-concave by Pr\'ekopa's theorem.
Its section moments at $t$, multiplied by $2r$, are
\[
  W_0(t)=\int_{t-r}^{t+r}p,\qquad
  W_1(t)=\int_{t-r}^{t+r}p\widetilde m,\qquad
  W_2(t)=\int_{t-r}^{t+r}S_\gamma.
\]
The unnormalized centered second moment is therefore
$\mathcal M(t)/(2r)$, where $\mathcal M=W_2-W_1^2/W_0$.
By Lemma~\ref{lem:central-moment}, $\mathcal M$ is maximal at $t=0$.
Since $W_2'(t)=S_\gamma(t+r)-S_\gamma(t-r)$ and $S_\gamma$ is even,
we have $W_2''(0)=2S_\gamma'(r)$. Similarly, writing
$\mu_r=\int_0^r p(s)\dd s$, we obtain
\[
  W_0(0)=2\mu_r,\qquad W_1(0)=0,\qquad W_1'(0)=2p(r)b.
\]
Consequently
\[
  0\ge\tfrac12\mathcal M''(0)
  =\tfrac12W_2''(0)-\frac{W_1'(0)^2}{W_0(0)}
  =S_\gamma'(r)-\frac{2p(r)^2b^2}{\mu_r}.
\]
The arithmetic mean $\mu_r/(rp(r))$ of $p(s)/p(r)$ on $[0,r]$ is at
least its geometric mean $e^L$. Substitution in
\eqref{eq:shear-quadratic} now gives
\[
  Q_r(b)\ge2\left(1-\frac{rp(r)}{\mu_r}\right)b^2
  \ge2(1-e^{-L})b^2.
\]

\subsection{Comparison with the central section}
\label{sec:tangent-comparison}

For the second bound in \eqref{eq:shear-bounds}, we use the one-sided
moments of the sheared density $G(z,y)=F(z,y+\gamma z)$. Splitting
at $y=0$ gives $S_\gamma(z)=H_+(z,0)+H_-(z,0)$. Let $V_b$ have
density $G(r,\cdot)/p(r)$, with mean $b$ and variance $v$. Its
\emph{one-sided first moments} and second moments are
\[
  \eta_\pm=\E[(\pm V_b)_+],\qquad u_\pm=\E[(\pm V_b)_+^2].
\]
Thus $H_\pm(r,0)=p(r)u_\pm$ and
$\partial_tH_\pm(r,0)=2p(r)\eta_\pm$. The bounds in
Section~\ref{sec:second-variation} justify differentiation.

By concavity, $\log H_\pm$ lies below its tangent plane at $(r,0)$.
Evaluating at $(0,\theta_\pm)$ for arbitrary real shifts
$\theta_+,\theta_-$ gives
\[
  \log\frac{H_\pm(0,\theta_\pm)}{H_\pm(r,0)}
  \le-r\,\partial_z\log H_\pm(r,0)
    +\theta_\pm\,\partial_t\log H_\pm(r,0).
\]
Multiplying by $u_\pm$ and rearranging gives
\begin{equation}
  \label{eq:tangent}
  -\frac{r}{p(r)}\,\partial_zH_\pm(r,0)
  \ge u_\pm\log\frac{H_\pm(0,\theta_\pm)}{p(r)u_\pm}
    -2\theta_\pm\eta_\pm.
\end{equation}
To make each logarithm at least $x$, it suffices to have
$H_\pm(0,\theta_\pm)\ge p(0)u_\pm$. Since $G(0,\cdot)/p(0)$ has
mean $0$ and $y\mapsto(\pm y+t)_+^2$ is convex, Jensen's inequality
gives $H_\pm(0,t)\ge p(0)t^2$ for $t\ge0$. We therefore take
$\theta_\pm=\sqrt{u_\pm}$. Using
$2\sqrt{u_\pm}\,\eta_\pm\le u_\pm+\eta_\pm^2$ bounds the right side
of \eqref{eq:tangent} below by $(x-1)u_\pm-\eta_\pm^2$.

Now $u_++u_-=v+b^2$. Since $\eta_++\eta_-=\E|V_b|$ and
$\eta_+-\eta_-=b$, we also have
\[
  \eta_+^2+\eta_-^2
  =\tfrac12\big((\E|V_b|)^2+b^2\big)\le v/2+b^2.
\]
Thus $-rS_\gamma'(r)/p(r)\ge(x-2)b^2+(x-3/2)v$, which gives the
second bound in \eqref{eq:shear-bounds} by \eqref{eq:shear-quadratic}.

\begin{proof}[Proof of Proposition~\ref{prop:local}]
For $x\le3/2$ we have $0\le L\le3/2$ by \eqref{eq:drop-comparison}.
The concave function $2(1-e^{-t})-t$ is nonnegative at both endpoints
of this interval, since $e^{3/2}>4$. Thus the first bound in
\eqref{eq:shear-bounds} gives $Q_r(b)\ge Lb^2$. For $x\ge3/2$ the
second gives
\[
  Q_r(b)-Lb^2\ge(x-L)b^2+(x-3/2)v\ge(x-3/2)v.
\]
Minimizing over $b$ as in \eqref{eq:shear-minimum} proves
\eqref{eq:local}.
\end{proof}

\section{The triangle inequality and its deficit}
\label{sec:triangle-inequality}

Let $(Z,Y)$ be a regularized pair and $0<q<\infty$.
The bounds in Section~\ref{sec:second-variation} and the oddness of
$m$ allow us to apply Lemma~\ref{lem:weighted-variance}. Since $waB$
is even, combining \eqref{eq:variation} and
\eqref{eq:weighted-variance} gives
\begin{equation}
  \label{eq:combined-bound}
  \frac{\N_q''(0)}{q\N_q(0)}
  \ge2\int_0^\infty wa\left(B-\frac{d^2}{L'}\right)\dd r\ge0,
\end{equation}
where the last inequality is Proposition~\ref{prop:local}. This proves
convexity along every line of regularized projections. To retain
strictness when we pass to a limit, we compare
\eqref{eq:combined-bound} with the second derivative of standard
deviation.

\subsection{Reduction to a curvature bound}
\label{sec:curvature-criterion}

Let $(Z,Y)$ be any pair with finite second moments and positive
definite covariance matrix $\Sigma$. Differentiating
$\sigma(t)^2=\Sigma_{11}+2t\Sigma_{12}+t^2\Sigma_{22}$ gives
\begin{equation}
  \label{eq:sigma-curvature}
  \sigma''(0)=\frac{\det\Sigma}{\sigma(0)^3}>0.
\end{equation}
Replacing $(Z,Y)$ by $(\alpha Z,\beta Y)$ with $\alpha,\beta>0$
replaces $\N_q(t)$ by $\alpha\N_q(\beta t/\alpha)$ and likewise for
$\sigma$. Hence both second derivatives at $0$, when they exist, are
multiplied by $\beta^2/\alpha$.

For a regularized pair, the marginal and joint peaks become
$p(0)/\alpha$ and $F(0,0)/(\alpha\beta)$. We may therefore impose
the normalization
\begin{equation}
  \label{eq:normalization}
  p(0)=F(0,0)=1
\end{equation}
by taking $\alpha=p(0)$ and $\beta=F(0,0)/\alpha$ in the original
coordinates.

\begin{proposition}
  \label{prop:curvature-criterion}
  Fix $0<q<\infty$ and $c\in\R$. Inequality~\eqref{eq:deficit} holds
  with constant $c$ in every dimension if and only if
  \[
    \N_q''(0)\ge c\,\sigma''(0)
  \]
  for every regularized pair satisfying \eqref{eq:normalization}.
\end{proposition}

\begin{proof}
For a fixed law, \eqref{eq:deficit} says that
$N_{q,\bX}-c\sigma_{\bX}$ is subadditive. By positive homogeneity
this is equivalent to convexity. Restricting to the directions $(1,t)$
for a regularized pair proves necessity.

Conversely, undo the normalization by scaling. For a regularized pair
$(Z,Y)$ put $Z_s=(1-s)Z+sY$. The pair $(Z_s,Y-Z)$ is an invertible
linear image of $(Z,Y)$ for every $s$. Since $Z_{s+t}=Z_s+t(Y-Z)$,
the assumed derivative bound applied to these pairs gives convexity of
\[
  s\longmapsto N_q(Z_s)-c\sqrt{\Var Z_s}.
\]
Its midpoint inequality on $[0,1]$ gives
\begin{equation}
  \label{eq:pair-deficit}
  N_q(Z)+N_q(Y)-N_q(Z+Y)
  \ge c\big(\sqrt{\Var Z}+\sqrt{\Var Y}-\sqrt{\Var(Z+Y)}\big).
\end{equation}

To remove the regularization, take any even log-concave pair, possibly
supported on a line or at a point. Condition on the disk of radius
$j$ about the origin and add independent centered Gaussian noise of
variance $j^{-2}$ in each coordinate. The covariance matrices converge
by finiteness of the second moments. We check convergence of the
entropy exponentials in each fixed direction.

For a nonconstant projection in a unit direction, let $p$ and $p_j$
be the original and approximating densities. Then $p_j\to p$ in
$L^1$. Indeed, conditioning on the disks gives convergence in total
variation, projection contracts this distance, and the Gaussian
kernels form an approximate identity. Moreover
$p(z)\le Ae^{-a_0|z|}$ for some $A,a_0>0$. For unbounded support
this follows by extending a secant of $\log p$ from $0$ to a point
where $p$ is smaller. On bounded support it follows from boundedness
of $p$.

For large $j$ the marginal after conditioning is bounded by $2p$.
Thus for a standard normal $W$,
$p_j(z)\le2Ae^{-a_0|z|}\E e^{a_0|W|}$. This gives an integrable
majorant for $p_j^q$ for each $q>0$, and also for $|p_j\log p_j|$,
since $|u\log u|/\sqrt u$ is bounded on every bounded interval of
positive $u$. Every subsequence has a further subsequence converging
almost everywhere. Dominated convergence along each such subsequence
proves convergence of the entropy integrals for the full sequence.
For a constant projection only the Gaussian noise remains, and its
entropy exponential tends to $0$. By homogeneity this proves
convergence for all three projections in \eqref{eq:pair-deficit}.

Now translate the center of $\bX$ to the origin and take
$(Z,Y)=(\langle\bu,\bX\rangle,\langle\bv,\bX\rangle)$. This pair is
even and log-concave on its linear span, so \eqref{eq:pair-deficit}
gives \eqref{eq:deficit} even for collinear $\bu,\bv$.
\end{proof}

In particular, \eqref{eq:combined-bound} and
Proposition~\ref{prop:curvature-criterion} with $c=0$ give the
triangle inequality at every finite positive order. Since $N_{q,\bX}$
is absolutely homogeneous and positive off the origin, this proves
the norm assertion at these orders. For the best constant the same
proposition gives
\begin{equation}
  \label{eq:curvature-ratio}
  C_q=\inf_{(Z,Y)}\frac{\N_q''(0)}{\sigma''(0)},
\end{equation}
where the infimum runs over regularized pairs satisfying
\eqref{eq:normalization}.

\subsection{Integrating the remainder}
\label{sec:integrated-remainder}

Under \eqref{eq:normalization} we have $p\le1$ and $F\le1$.
The logarithmic drop $x$ increases from $0$ to $\infty$ with
$\rmd x=a(r)\dd r$. For $x>0$, let $r=r(x)$ be the unique
radius with $p(r)=e^{-x}$ and define the \emph{remainder}
\begin{equation}
  \label{eq:section-remainder}
  R_F(x)=r\left(B-\frac{d^2}{L'}\right)
  =\min_{b\in\R}\big(Q_r(b)-Lb^2\big)\ge(x-3/2)_+v.
\end{equation}
Here we used \eqref{eq:shear-minimum} and
Proposition~\ref{prop:local}. Changing variables in
\eqref{eq:combined-bound} gives
\begin{equation}
  \label{eq:integrated-remainder}
  \N_q''(0)
  \ge2q\N_q(0)w(0)\int_0^\infty e^{-qx}\frac{R_F(x)}{r}\dd x
  \ge4q\int_0^\infty e^{-(q+1)x}R_F(x)\dd x.
\end{equation}
For the second inequality, $2rp(r)\le\int_{-r}^r p\le1$ gives
$1/r\ge2e^{-x}$. Also $w(0)=(\int p^q)^{-1}=\N_q(0)^{q-1}$, with
both sides equal to $1$ at $q=1$. Thus
$w(0)\N_q(0)=\N_q(0)^q\ge1$, since $p\le1$ implies $\N_q(0)\ge1$.

To compare the two curvatures, we need a lower bound on $v$ and an
upper bound on $\sigma''(0)$. We record also the bounds on $M$ needed
in Section~\ref{sec:sharp-lower-bound}.

\begin{lemma}
  \label{lem:normalized-bounds}
  For a regularized pair satisfying \eqref{eq:normalization} and
  every $r\ge0$,
  \begin{equation}
    \label{eq:normalized-bounds}
    \frac{p(r)^3}{12}\le M(r)\le M(0)\le\frac12,\qquad
    \sigma''(0)\le\frac{12^{3/2}\pi^2}{16}.
  \end{equation}
\end{lemma}

\begin{proof}
Suppose $W$ has density bounded by $\Lambda$. For $b\in\R$ and
$s\ge0$ the interval $[b-s,b+s]$ has mass at most $2\Lambda s$.
Integrating $\Pr(|W-b|>s)\ge(1-2\Lambda s)_+$ against $\dd s$ and
$2s\dd s$ gives
\begin{equation}
  \label{eq:density-cap}
  \E|W-b|\ge\frac{1}{4\Lambda},\qquad
  \E(W-b)^2\ge\frac{1}{12\Lambda^2}.
\end{equation}
The conditional density at $r$ is bounded by $1/p(r)$, so
$v(r)\ge p(r)^2/12$. Applying the same estimate to $p$ gives
$\sigma(0)^2\ge1/12$.

For an upper bound on variance, let $f$ be an even log-concave
probability density on the line. The tail $T(s)=2\int_s^\infty f$
is log-concave on $[0,\infty)$ by Pr\'ekopa's theorem. The tangent
to $\log T$ at $s=0$ gives $T(s)\le e^{-2f(0)s}$. Integrating
against $2s\dd s$ bounds the variance by $1/(2f(0)^2)$. Apply this
to the probability density $F(0,\cdot)$ to get $M(0)\le1/2$.
Lemma~\ref{lem:central-moment} gives $M(r)\le M(0)$.

It remains to bound $\det\Sigma$ in \eqref{eq:sigma-curvature}.
Applying $\Sigma^{-1/2}$ to the pair gives a law with identity
covariance. Denote its density by $\widetilde F$. By
\eqref{eq:normalization},
$\widetilde F(0)=\sqrt{\det\Sigma}\,F(0,0)=\sqrt{\det\Sigma}$.
For any unit vector $\bu$, the marginal in the perpendicular
direction has variance $1$ and density at $0$ equal to the integral
of $\widetilde F$ over $\R\bu$. The variance estimate just proved
gives $2\int_0^\infty\widetilde F(s\bu)\dd s\le1/\sqrt2$.
Comparing the values at $s,t$ to the chord of
$\log\widetilde F(\cdot\,\bu)$ between $0$ and $s+t$ gives
\[
  \widetilde F(0)\widetilde F((s+t)\bu)
  \le\widetilde F(s\bu)\widetilde F(t\bu)\qquad(s,t\ge0).
\]
Integrating over the quadrant, we obtain
\[
  \widetilde F(0)\int_0^\infty r\widetilde F(r\bu)\dd r
  \le\left(\int_0^\infty\widetilde F(s\bu)\dd s\right)^2\le1/8.
\]
Integrating over the unit circle and using $\int_{\R^2}\widetilde F=1$
gives $\sqrt{\det\Sigma}=\widetilde F(0)\le\pi/4$, as desired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:section-remainder} and Lemma~\ref{lem:normalized-bounds},
$R_F(x)\ge(x-3/2)_+e^{-2x}/12$. Thus
\eqref{eq:integrated-remainder} gives
\[
  \N_q''(0)\ge\frac q3\int_{3/2}^\infty(x-3/2)e^{-(q+3)x}\dd x
  =\frac{qe^{-3(q+3)/2}}{3(q+3)^2}.
\]
Thus \eqref{eq:curvature-ratio} and the upper bound on $\sigma''(0)$
give
\begin{equation}
  \label{eq:positive-constant}
  C_q\ge\frac{16qe^{-3(q+3)/2}}
              {3\pi^2\,12^{3/2}(q+3)^2}>0.
\end{equation}
This proves \eqref{eq:deficit} and the equality assertion, as observed
after the statement of the theorem.

For the endpoint $q=\infty$, fix a projection $Z$ with density $p$.
Write $H=\|p\|_\infty$ and $\|p\|_q=(\int p^q)^{1/q}$ for $q>1$.
For $0<\varepsilon<H$,
\[
  (H-\varepsilon)|\{p>H-\varepsilon\}|^{1/q}
  \le\|p\|_q\le H^{1-1/q}.
\]
The set on the left has positive finite measure. Taking $q\to\infty$
and then $\varepsilon\downarrow0$ gives $\|p\|_q\to H$, so
\[
  N_q(Z)=\|p\|_q^{q/(1-q)}\longrightarrow1/H=N_\infty(Z).
\]
We may therefore pass to the limit in the triangle inequality for
the three fixed projections. Constant projections contribute $0$
throughout.
\end{proof}

\section{The sharp lower bound}
\label{sec:sharp-lower-bound}

Inequality~\eqref{eq:positive-constant} loses an exponential factor
as $q$ grows because we used only $x\ge3/2$ in
\eqref{eq:integrated-remainder}. Since
\[
  q\int_0^\infty e^{-(q+1)x}x^2\dd x=\frac{2q}{(1+q)^3},
\]
the lower bound for $C_q$ in Theorem~\ref{thm:optimal-order} will
follow if $R_F(x)\gtrsim x^2$ for small positive $x$. Throughout
this section $(Z,Y)$ is a regularized pair satisfying
\eqref{eq:normalization}, and we use the change of variables from
Section~\ref{sec:integrated-remainder}.

For small $x$, the mass lost in going from the central section to
the section at $r$ is $1-e^{-x}\asymp x$. To see why the second
moment can decrease by as little as the \emph{square} of this loss,
cut the triangular section $(1-|y|)_+$ at height $1-\delta$,
$0<\delta<1$. The cap in Figure~\ref{fig:cap} has mass $\delta^2$.
Since it lies over $[-\delta,\delta]$, its second moment is at most
$\delta^4$, and in fact equals $\delta^4/6$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=2.55cm,y=1.75cm,font=\small,line join=round]
    \fill[black!6] (-1,0)--(-.4,.6)--(.4,.6)--(1,0)--cycle;
    \fill[black!32] (-.4,.6)--(0,1)--(.4,.6)--cycle;
    \draw[thin,black!60,dashed] (-.4,0)--(-.4,.6) (.4,0)--(.4,.6);
    \draw[thin,densely dotted] (-1.04,.6)--(-.4,.6) (-1.04,1)--(0,1);
    \draw[semithick] (-1,0)--(0,1)--(1,0);
    \draw[thick] (-.4,.6)--(.4,.6);
    \draw[thin,->] (-1.1,0)--(1.15,0) node[right] {$y$};
    \foreach \x/\lab in {-1/-1,-.4/-\delta,0/0,.4/\delta,1/1}
      \draw (\x,0)--++(0,-.04) node[below,inner sep=2pt] {$\lab$};
    \node[left] at (-1.04,1) {$1$};
    \node[left] at (-1.04,.6) {$1-\delta$};
    \node[anchor=west] at (1.51,.47) {$\displaystyle
      \begin{aligned}
        2\int_0^\delta(\delta-y)\dd y &=\delta^2,\\
        2\int_0^\delta y^2(\delta-y)\dd y &=\delta^4/6.
      \end{aligned}
    $};
  \end{tikzpicture}
  \caption{Mass and second moment of the shaded cap.}
  \label{fig:cap}
\end{figure}

Lemma~\ref{lem:moment-loss} shows that the second moment must decrease
by at least a constant times the square of the mass lost.
Lemma~\ref{lem:small-drop} then converts this loss into a lower bound
for $R_F(x)$.

\subsection{Loss of mass and loss of second moment}

\begin{lemma}
  \label{lem:moment-loss}
  Let $(Z,Y)$ be regularized and satisfy \eqref{eq:normalization}.
  For $r\ge0$ with $p(r)\ge1/2$ we have
  \[
    M(0)-M(r)\gtrsim\big(1-p(r)\big)^2.
  \]
\end{lemma}

\begin{proof}
We apply the reflection argument of Lemma~\ref{lem:central-moment}
to one-sided first moments. Their integrals give second moments, and
their slopes at $0$ are the negatives of the half-section masses.

\emph{Matching the two halves.}
Center the sections by writing $f_r(y)=F(r,m(r)+y)$ and
$f_0(y)=F(0,y)$. For $f=f_r$ or $f_0$ and $s\in\R$, set
\[
  A_f^\pm(s)=\int_{\R}(\pm y-s)_+f(y)\dd y.
\]
The two functions agree at $s=0$ because $\int_{\R}yf(y)\dd y=0$.
For each $t\ge0$ choose shifts $\tau_\pm=\tau_\pm(t)\ge0$, depending
on $f$, so that
\begin{equation}
  \label{eq:balance}
  \tau_++\tau_-=2t,\qquad A_f^+(\tau_+)=A_f^-(\tau_-)=:D_f(t).
\end{equation}
For $t>0$, as $\tau_+$ runs from $0$ to $2t$, the difference
$A_f^+(\tau_+)-A_f^-(2t-\tau_+)$ decreases strictly from a positive
to a negative value. Thus the shifts exist and are unique. Both
vanish at $t=0$, and for $f_0$ symmetry gives $\tau_+=\tau_-=t$.

Write $D_r=D_{f_r}$ and $D_0=D_{f_0}$. To compare them, consider
the function
\[
  (z,s)\longmapsto\int_{\R}(y-s)_+F(z,y)\dd y,
\]
which is log-concave by Pr\'ekopa's theorem, as for $H_\pm$ in
Section~\ref{sec:central-section}. With the shifts chosen for $f_r$,
its values at $(r,m(r)+\tau_+)$ and $(-r,-m(r)+\tau_-)$ both equal
$D_r(t)$ by evenness of $F$. Its value at their midpoint is $D_0(t)$.
Thus $D:=D_0-D_r\ge0$.

\emph{The integral and the initial slope.}
Write $P_\pm(t)=\int_{\{\pm y>\tau_\pm(t)\}}f(y)\dd y$ for the
\emph{tail masses}. Since $(A_f^\pm)'(\tau_\pm)=-P_\pm<0$, the
implicit function theorem gives smooth shifts in \eqref{eq:balance}.
Differentiating, we find
\begin{equation}
  \label{eq:harmonic-mean}
  \tau_\pm'=\frac{2P_\mp}{P_++P_-},\qquad
  -D_f'=\frac{2P_+P_-}{P_++P_-}.
\end{equation}
Both shifts increase, and at least one tends to $\infty$ since their
sum is $2t$. Their common moment tends to $0$, so the other shift
must tend to $\infty$ as well. By \eqref{eq:balance},
\[
  2D_f(t)\dd t
  =A_f^+(\tau_+)\dd\tau_++A_f^-(\tau_-)\dd\tau_-.
\]
Integrating and using
$2\int_0^\infty(\pm y-s)_+\dd s=(\pm y)_+^2$ gives
\[
  4\int_0^\infty D_f(t)\dd t
  =2\int_0^\infty\big(A_f^+(s)+A_f^-(s)\big)\dd s
  =\int_{\R}y^2f(y)\dd y.
\]
At $t=0$ the harmonic mean in \eqref{eq:harmonic-mean} is at most
the arithmetic mean $\tfrac12\int f$, with equality for $f_0$.
Subtraction gives
\begin{equation}
  \label{eq:moment-loss}
  E:=M(0)-M(r)=4\int_0^\infty D(t)\dd t,\qquad
  -D'(0)\ge\tfrac12(1-p(r)).
\end{equation}
It remains to bound $|D'(0)|^2$ by a constant times $E$.

\emph{Uniform derivative bounds.}
We show that $|D_f'''|\lesssim1$ on $[0,\varepsilon_0]$ for some
absolute $\varepsilon_0>0$. Write $\mu=\int f\ge1/2$. Since $f\le1$,
applying \eqref{eq:density-cap} to $f/\mu$ gives
$A_f^\pm(0)=\frac12\int|y|f(y)\dd y\ge\mu^2/8$. By Cauchy--Schwarz,
\[
  A_f^\pm(0)^2
  \le P_\pm(0)\int y^2f(y)\dd y\le P_\pm(0)/2,
\]
where the last inequality is Lemma~\ref{lem:normalized-bounds}.
Thus $P_+(0)$ and $P_-(0)$ are bounded below by an absolute
constant. Since $f\le1$, the masses on either side of $s$ remain
bounded below for $s$ in a fixed neighborhood of $0$.

For such $s$, the tangent line to $\log f$ gives
$f(u)\le f(s)\exp((u-s)f'(s)/f(s))$. If $f'(s)>0$, integrating over
$u\le s$ yields $\int_{-\infty}^s f\le f(s)^2/f'(s)$. If $f'(s)<0$,
we integrate over $u\ge s$. Thus
\[
  |f'(s)|
  \le\frac{f(s)^2}{\min\{\int_{-\infty}^s f,\int_s^\infty f\}}
  \lesssim1.
\]
Since $0\le\tau_\pm\le2t$, both $\tau_+$ and $-\tau_-$ lie in this
neighborhood for sufficiently small $t$. Then $|\tau_\pm'|\le2$ and
$P_\pm'=-f(\pm\tau_\pm)\tau_\pm'$ are bounded. The denominator in
\eqref{eq:harmonic-mean} is bounded away from $0$. Differentiating
the first formula now bounds $\tau_\pm''$, and the bound on $f'$
then bounds $P_\pm''$. Differentiating the second formula twice
proves the claim.

\emph{Recovering the slope from the integral.}
To isolate the linear term in the Taylor expansion of
$D(\varepsilon s)$, we choose a quadratic $P$ with
$\int_0^1P(s)(1,s,s^2)\dd s=(0,1,0)$. Solving gives
$P(s)=-36+192s-180s^2$. Thus for $0<\varepsilon\le\varepsilon_0$,
\[
  \varepsilon D'(0)
  =\int_0^1P(s)D(\varepsilon s)\dd s+O(\varepsilon^3).
\]
Since $D\ge0$, the integral has absolute value at most
$\frac{E}{4\varepsilon}\max_{0\le s\le1}|P(s)|$ by
\eqref{eq:moment-loss}. Hence
\[
  |D'(0)|\lesssim E/\varepsilon^2+\varepsilon^2.
\]
Choose $\varepsilon=E^{1/4}$ if $0<E\le\varepsilon_0^4$. If $E=0$
then $D=0$. For $E>\varepsilon_0^4$, \eqref{eq:harmonic-mean} gives
$|D'(0)|\le1/2$. Thus $|D'(0)|^2\lesssim E$ in all cases, which
proves the lemma by \eqref{eq:moment-loss}.
\end{proof}

\subsection{From the loss of moment to the derivative}

The two shifts in Section~\ref{sec:tangent-comparison} were chosen
to bound each logarithm separately. We now shift in opposite
directions to make the two logarithms equal.

\begin{lemma}
  \label{lem:small-drop}
  For every regularized pair satisfying \eqref{eq:normalization},
  the remainder in \eqref{eq:section-remainder} satisfies
  $R_F(x)\gtrsim x^2$ for $0<x\le1/2$.
\end{lemma}

\begin{proof}
By \eqref{eq:section-remainder} we need a lower bound for
$Q_r(b)-Lb^2$ uniform in $b$. Since $x/2\le L\le x\le1/2$ by
\eqref{eq:drop-comparison}, the first bound in
\eqref{eq:shear-bounds} and $e^{-L}\le1-L+L^2/2$ give
\[
  Q_r(b)\ge(2L-L^2)b^2\ge\tfrac32 Lb^2,\qquad
  Q_r(b)-Lb^2\ge\tfrac13Q_r(b).
\]
It therefore suffices to bound $Q_r(b)$ itself. When $|b|$ is
bounded away from $0$, we already have $Q_r(b)\gtrsim x$. For small
$|b|$ we will show that $Q_r(b)\gtrsim M(0)-M(r)$.

Use the sheared density $G$ and the notation of
Section~\ref{sec:tangent-comparison}. In particular, $V_b$ has the
conditional law on the section at $r$, and $\eta_\pm$ are its
one-sided first moments. Write $M_0=M(0)$, suppress $r$ in $p,M,v$,
and put $S=S_\gamma(r)=M+pb^2$. Choose $t\in\R$ so that
\[
  \frac{H_+(0,t)}{H_+(r,0)}
  =\frac{H_-(0,-t)}{H_-(r,0)}
  =\frac{M_0+t^2}{S}.
\]
The first ratio increases continuously from $0$ to $\infty$ and the
second decreases from $\infty$ to $0$. At their intersection the
numerators sum to $M_0+t^2$ and the denominators to $S$. Summing
\eqref{eq:tangent} with $\theta_+=t$ and $\theta_-=-t$ and using
$\eta_+-\eta_-=b$ and \eqref{eq:shear-quadratic} gives
\begin{equation}
  \label{eq:matched-shifts}
  pQ_r(b)\ge S\log\frac{M_0+t^2}{S}-2pb(t-b).
\end{equation}

We first bound the required shift $t$ when $|b|\le1/16$. Since
$p=e^{-x}>1/2$, the density of $V_b$ is bounded by $1/p\le2$.
Thus $\E|V_b|\ge1/8$ by \eqref{eq:density-cap}, and
$\eta_\pm=(\E|V_b|\pm b)/2\ge1/32$. By Jensen's inequality
$H_\pm(r,0)\ge p\eta_\pm^2$, so both denominators are bounded away
from $0$. One of $t,-t$ is nonpositive, so the corresponding
numerator is at most $H_\pm(0,0)=M_0/2$ by symmetry. Hence the
common ratio is bounded. Since $S\lesssim1$ by
\eqref{eq:normalized-bounds}, it follows that $|t|\lesssim1$.

To separate the change of mean from the loss of centered moment, write
\[
  \log\frac{M_0+t^2}{S}
  =\log\frac{M_0+t^2}{M+pt^2}+\log\frac{M+pt^2}{M+pb^2}.
\]
Apply $\log u\ge1-1/u$ to each term on the right and substitute in
\eqref{eq:matched-shifts}. Using $M=pv$ and then $S=p(v+b^2)$ gives
\begin{align*}
  pQ_r(b)
  &\ge S\,\frac{M_0-M+(1-p)t^2}{M_0+t^2}
    +S\,\frac{t^2-b^2}{v+t^2}-2pb(t-b)\\
  &=S\,\frac{M_0-M+(1-p)t^2}{M_0+t^2}
    +p(t-b)^2\frac{v-b^2-2bt}{v+t^2}.
\end{align*}
By Lemma~\ref{lem:normalized-bounds}, $v\ge p^2/12\ge1/48$. Since
$|t|$ is bounded, there is an absolute $b_0\in(0,1/16]$ such that
$v-b^2-2bt\ge0$ for $|b|\le b_0$. In that range we may discard the
last term. The first is at least a constant times $M_0-M$ since
$S\ge pv\gtrsim1$ and $M_0+t^2\lesssim1$.
Lemma~\ref{lem:moment-loss} now gives
$Q_r(b)\gtrsim(1-e^{-x})^2\asymp x^2$ for $|b|\le b_0$.
For $|b|>b_0$ the moving interval bound suffices. The result follows
by minimizing over $b$ in \eqref{eq:section-remainder}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:optimal-order}]
On $0<x\le1/(2+2q)$ we have $e^{-(q+1)x}\ge e^{-1/2}$.
Restricting \eqref{eq:integrated-remainder} to this interval and
applying Lemmas~\ref{lem:small-drop} and~\ref{lem:normalized-bounds},
we get
\[
  \N_q''(0)\gtrsim q\int_0^{1/(2+2q)}x^2\dd x
  \gtrsim\frac{q}{(1+q)^3}\,\sigma''(0).
\]
Taking the infimum in \eqref{eq:curvature-ratio} gives
$C_{q,n}^{\unif}\ge C_q\gtrsim q/(1+q)^3$. The stronger
lower bound for centrally symmetric planar uniform laws will follow
in Section~\ref{sec:planar}.
\end{proof}

\section{Sharpness and dimension}
\label{sec:sharpness}

Fix $0<q<\infty$. To bound $C_q$ from above we can choose both the
law and the directions. If \eqref{eq:deficit} holds with constant $c$
for a given $\bX$, then $N_{q,\bX}-c\sigma_{\bX}$ is convex. On any
line $Z+tY$ of projections we therefore have
\[
  c\le\frac{\N_q''(t)}{\sigma''(t)}
\]
wherever both second derivatives exist and $\sigma''(t)>0$.
This argument applies directly to uniform laws on convex bodies.

\subsection{The square}
\label{sec:square}

Let $(U,V)$ be uniform on $[-1,1]^2$. For $0<t<1$ the density $p_t$
of $U+tV$ is $1/2$ on $[-1+t,1-t]$ and decreases linearly on either
side to $0$ at $\pm(1+t)$. Its maximum is $1/2$ and its support has
length $2(1+t)$, also at $t=0,1$. By symmetry and scaling, for
$\bu=(u_1,u_2)$ we have
\[
  N_{0,(U,V)}(\bu)=2(|u_1|+|u_2|),\qquad
  N_{\infty,(U,V)}(\bu)=2\max(|u_1|,|u_2|).
\]
Each unit sphere contains a nontrivial line segment. At its endpoints
the triangle deficit vanishes for the entropy norm and is positive
for standard deviation. This rules out a positive constant in
\eqref{eq:deficit} at either endpoint order.

We use a superscript $\square$ for $\N_q$ and $\sigma$ when
$(Z,Y)=(U,V)$. For $0\le t\le1$ integration over the plateau and
the two sloping sides gives
\[
  \int p_t^q=2^{1-q}\left(1-t+\frac{2t}{1+q}\right).
\]
Putting $\lambda_q=(1-q)/(1+q)$, we obtain
\begin{equation}
  \label{eq:trapezoid}
  \N_q^\square(t)=
  \begin{cases}
    2(1+\lambda_q t)^{1/(1-q)}, & 0<q<\infty,\ q\ne1,\\
    2e^{t/2}, & q=1.
  \end{cases}
\end{equation}
The case $q=1$ follows by taking the limit. Since
$\Var(U+tV)=(1+t^2)/3$, twice differentiating on $0<t<1$ gives
\begin{equation}
  \label{eq:square-curvature}
  \frac{(\N_q^\square)''(t)}{(\sigma^\square)''(t)}
  =\frac{2\sqrt3\,q}{(1+q)^2}
   (1+t^2)^{3/2}\left(\frac{\N_q^\square(t)}{2}\right)^{2q-1}
  =:\Gamma_q(t).
\end{equation}
We define $\Gamma_q(0)$ and $\Gamma_q(1)$ by one-sided limits. This
matters at $0$, where the even function $\N_q^\square$ has positive
right derivative and hence a corner.

Letting $t\downarrow0$ gives
$C_{q,2}^{\unif}\le2\sqrt3\,q/(1+q)^2$. Projecting the
cube $[-1,1]^n$ onto its first two coordinates gives the same bound
for every $n\ge2$. For $0<q\le4$ this is already of the required
order $q/(1+q)^3$.

\subsection{A three-dimensional example}
\label{sec:three-dimensional-example}

For large $q$ we need a further factor of $1/q$. We construct a body
in $\R^3$ whose planar marginal has the sections of
Figure~\ref{fig:cap}. A cut of height $\delta$ removes a fraction
$\delta^2$ of the mass. We want this fraction to be of order $1/q$
in the interior, with the support bounded independently of $q$.

Fix $q\ge4$ and let
\[
  \delta(z)=
  \begin{cases}
    \dfrac{|z|}{\sqrt q(1-|z|)}, & |z|<1,\\
    +\infty, & |z|\ge1.
  \end{cases}
\]
Since $\delta$ is even and convex on $(-1,1)$,
\[
  K_q=\{(z,y,u):|u|+\max\{|y|,\delta(z)\}\le1\}
\]
is a centrally symmetric convex body. Its fiber over $(z,y)$ has
length $2(1-\max\{|y|,\delta(z)\})_+$ for $|z|<1$. The first two
coordinates $(Z,Y)$ of a uniform point of $K_q$ therefore have density
\[
  F(z,y)=k_q(1-\max\{|y|,\delta(z)\})_+
  \qquad(|z|<1),
\]
where $k_q=2/|K_q|$ and $F$ vanishes for $|z|\ge1$. Subtracting the
mass and second moment in Figure~\ref{fig:cap} from $1$ and $1/6$,
respectively, gives
\[
  m=0,\qquad p=k_q(1-\delta^2),\qquad
  M=\tfrac{k_q}{6}(1-\delta^4)\qquad(\delta<1).
\]
In particular, $M(0)-M(z)=(p(0)-p(z))^2/(6k_q)$ on the support of $Z$.

The support of $Z$ lies in $[-1,1]$, so Jensen's inequality gives
$\N_q(0)\le2$. Also $k_q\ge1/2$ since $p\le k_q$. On the rectangle
$|z|\le1/2$, $1/2\le y\le3/4$ we have $\delta(z)\le1/2$ and hence
$F\ge1/8$. It follows that $\Var Y\gtrsim1$. By symmetry in $y$ and
\eqref{eq:sigma-curvature},
$\sigma''(0)=\Var(Y)/\sqrt{\Var Z}\gtrsim1$.

If $c$ satisfies \eqref{eq:deficit} for the uniform law on $K_q$,
then $\N_q-c\sigma$ is even and convex. Hence
\[
  L_c(t):=\N_q(0)+c\big(\sigma(t)-\sigma(0)\big)\le\N_q(t).
\]
Since the density has corners, we bound $\N_q$ above by a twice
differentiable function agreeing with it at $t=0$. The equality case
of H\"older's inequality suggests testing the density $p_t$ of $Z+tY$
against $\varphi=p^{q-1}$. With $H(t)=\E\varphi(Z+tY)$ we have
\[
  H(t)\le\|p_t\|_q\|p\|_q^{q-1},\qquad
  \N_q(t)\le U_q(t):=
  \N_q(0)\left(\frac{H(t)}{H(0)}\right)^{q/(1-q)}
\]
near $t=0$. The second inequality uses $H(0)=\int p^q$ and
$q/(1-q)<0$.

The function $\delta^2$ is twice continuously differentiable at $0$.
At the endpoints of its support, $p$ vanishes linearly. Since
$q-1\ge3$, $\varphi$ and its first two derivatives extend continuously
by $0$ there. Thus we can differentiate $H$ twice under the
expectation. Symmetry in $y$ gives $H'(0)=0$, and $m=0$ gives
\[
  H''(0)=\E[Y^2\varphi''(Z)]
  =\int M\varphi''=-(q-1)\int p^{q-2}p'M'.
\]
The twice differentiable function $U_q-L_c$ is nonnegative near $0$
and vanishes at $0$. Thus $L_c''(0)\le U_q''(0)$, without any
assumption that $\N_q''(0)$ exists. The factor $-(q-1)$ in $H''(0)$
cancels the denominator of the exponent $q/(1-q)$, giving
\[
  c\,\sigma''(0)
  \le q\N_q(0)\frac{\int p^{q-2}p'M'}{\int p^q}.
\]
On the positive half of the support put $s=z/(1-z)$, so
$0<s<\sqrt q$. Then $\delta=s/\sqrt q$,
$\delta'=(1+s)^2/\sqrt q$ and $\rmd z=\rmd s/(1+s)^2$.
Hence
\[
  \frac{\int p^{q-2}p'M'}{\int p^q}
  =\frac{4}{3q^3}\,
   \frac{\int_0^{\sqrt q}s^4(1+s)^2(1-s^2/q)^{q-2}\dd s}
        {\int_0^{\sqrt q}(1-s^2/q)^q(1+s)^{-2}\dd s}.
\]
For $q\ge4$ the integral in the numerator is at most
$\int_0^\infty s^4(1+s)^2e^{-s^2/2}\dd s$. The denominator is at
least $(3/4)\int_0^{1/2}(1+s)^{-2}\dd s=1/4$, since
$(1-s^2/q)^q\ge1-s^2\ge3/4$ on this interval. The ratio on the
left is therefore $O(q^{-3})$, and $c\lesssim q^{-2}$ follows from
the bounds on $\N_q(0)$ and $\sigma''(0)$.

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:optimal-order}]
The square gives $C_{q,2}^{\unif}\lesssim q/(1+q)^2$ for
all $q>0$. For $n\ge3$ the cube gives the desired order when $q\le4$.
For $q\ge4$, take $K_q$ in dimension $3$ and its product with a cube
in higher dimensions. Projection onto the first two coordinates gives
the same bound $c\lesssim q^{-2}$ in each case. Thus
\[
  \frac{q}{(1+q)^3}\lesssim C_q\le C_{q,n}^{\unif}
  \lesssim\frac{q}{(1+q)^3}\qquad(n\ge3).\qedhere
\]
\end{proof}

\section{The exact constant for uniform measures in the plane}
\label{sec:planar}

We now show that the square determines the best constant for all
centrally symmetric planar convex bodies. Recall the function
$\Gamma_q$ of \eqref{eq:square-curvature}, extended to $[0,1]$ by
one-sided limits.

\begin{theorem}
  \label{thm:planar-constant}
  For every $0<q<\infty$,
  \begin{equation}
    \label{eq:planar-constant}
    C_{q,2}^{\unif}
    =\min_{0\le t\le1}\Gamma_q(t)=\Gamma_q(t_q),
  \end{equation}
  where $t_q=0$ for $q\ge1/2$. For $0<q<1/2$, $t_q$ is the
  positive root of
  \[
    (2-q)t^2+3(1+q)t=1-2q.
  \]
\end{theorem}

For the square, the calculation in Section~\ref{sec:square} gives
$C_{q,2}^{\unif}\le\min_{0\le t\le1}\Gamma_q(t)$.
The threshold $q=1/2$ is visible at $t=0$. In
\eqref{eq:square-curvature} the factor $(1+t^2)^{3/2}$ has
derivative $0$ there, so \eqref{eq:trapezoid} gives
\[
  \frac{\Gamma_q'(0+)}{\Gamma_q(0)}
  =(2q-1)\frac{(\N_q^\square)'(0+)}{\N_q^\square(0)}
  =\frac{2q-1}{1+q}.
\]
For $q\ge1/2$ both factors depending on $t$ are nondecreasing.
For $q<1/2$ the logarithmic derivative has the sign of
$(2-q)t^2+3(1+q)t+2q-1$. This polynomial increases from a negative
value at $0$ to a positive value at $1$, proving the assertion about
$t_q$.

For the lower bound we first treat polygons. We estimate the second
variation in terms of chord lengths alone, then use a bound on the
covariance determinant to reduce the problem to a comparison of
one-dimensional marginals. For $q\ge1/2$ we can bound the entropy
and variance separately. For $q<1/2$ we choose a projection of the
square with the same entropy as the given marginal and compare the
variances. We pass to general convex bodies at the end.

\subsection{The second variation for a polygon}
\label{sec:polygon-variation}

Let $(Z,Y)$ be uniform on an origin-symmetric convex polygon $K$ with
no vertical edge. We use the notation of
Section~\ref{sec:second-variation} on the interior of the support of
each marginal. The vertical chord at $z$ is an interval $[f(z),g(z)]$
with midpoint $m(z)$ and \emph{half-length} $\ell(z)$. Thus
$f=m-\ell$ and $g=m+\ell$. The function $\ell$ is even and concave
on the support $[-R,R]$, with $\ell(\pm R)=0$. Rescale the
coordinates separately so $\ell(0)=1$ and $|K|=4$. This preserves
the curvature ratio by the scaling calculation in
Section~\ref{sec:curvature-criterion}. The conditional law on each
chord is uniform with variance $\ell^2/3$. Hence
\begin{equation}
  \label{eq:polygon-sections}
  p=\ell/2,\qquad M=\ell^3/6,\qquad aB=(\ell')^2,\qquad
  \int_0^R\ell=1,
\end{equation}
where the derivatives in $a$ and $B$ exist almost everywhere on
$(-R,R)$. Here and below, integrals involving the boundary slopes
are over the interior of the projected interval.

For polygons we use the covariance identity of~\cite[Theorem~1.1]{Kplanar},
\begin{equation}
  \label{eq:polygon-variation}
  \frac{\N_q''(0)}{q\N_q(0)}
  =-\Cov_w(g',f')=\E_w[(\ell')^2]-\Var_w(m').
\end{equation}
The last equality uses $\E_w\ell'=0$ by symmetry. In view of
\eqref{eq:polygon-sections}, the right side agrees with that of
\eqref{eq:variation}. Lemma~\ref{lem:variation} applies only to
regularized pairs, so we differentiate the polygonal integrals
directly, following~\cite[Section~2]{Kplanar}.

\emph{Following the upper endpoint.}
Let $g_t$ and $f_t$ be the upper and lower boundary functions of the
polygon after the shear $(u,y)\mapsto(u+ty,y)$. For small $|t|$ we
label each vertical chord by the original abscissa $x_g$ of its
upper endpoint (Figure~\ref{fig:chord}). If $x_f$ is the original
abscissa of its lower endpoint, the endpoints have the same new
abscissa
\[
  z=x_g+tg(x_g)=x_f+tf(x_f).
\]
In this parametrization the density of $Z+tY$ is
\[
  P_t(x_g):=p_t(z)=\frac{g(x_g)-f(x_f)}{|K|}.
\]
Since $f$ and $g$ have bounded slopes, both maps to $z$ are
increasing with slopes bounded away from $0$ for small $|t|$.
Their images coincide because $f$ and $g$ agree at $\pm R$. Thus
for fixed $x_g$, both $x_f$ and $P_t(x_g)$ are Lipschitz in $t$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=1.08cm,y=.93cm,font=\small,line join=round]
    \coordinate (A) at (.25,1.15);
    \coordinate (B) at ({89/68},{-329/340});
    \draw[fill=black!5,semithick]
      (-2,0)--(-1,1.4)--(1,1)--(2,0)--(1,-1.4)--(-1,-1)--cycle;
    \draw[thin,black!60] (-2,0)--(2,0);
    \draw[thin,dashed]
      (A)--(.25,0) node[below] {$x_g$}
      (B)--({89/68},0) node[above] {$x_f$};
    \draw[line width=1.15pt] (A)--(B);
    \fill (A) circle (1.65pt) node[above right] {$(x_g,g(x_g))$};
    \fill (B) circle (1.65pt) node[below right] {$(x_f,f(x_f))$};
    \node at (3.55,0) {$\xrightarrow{(u,y)\mapsto(u+ty,y)}$};
    \begin{scope}[shift={(7.1,0)}]
      \draw[fill=black!5,semithick]
        (-2,0)--(-.3,1.4)--(1.5,1)--(2,0)--(.3,-1.4)--(-1.5,-1)--cycle;
      \draw[thin,black!60] (-2,0)--(2,0);
      \draw[line width=1.15pt] (.825,1.15)--(.825,{-329/340});
      \fill (.825,1.15) circle (1.65pt) node[above right] {$(z,g_t(z))$};
      \fill (.825,{-329/340}) circle (1.65pt)
        node[below right] {$(z,f_t(z))$};
      \node[below left] at (.825,0) {$z$};
    \end{scope}
  \end{tikzpicture}
  \caption{The shear brings the two endpoints to the same abscissa $z$.}
  \label{fig:chord}
\end{figure}

At fixed $x_g$ we have
$\partial_t x_f=(g(x_g)-f(x_f))/(1+tf'(x_f))$, so
\[
  \partial_tP_t(x_g)=-P_t(x_g)f_t'(z),\qquad
  g_t'(z)=\frac{g'(x_g)}{1+tg'(x_g)},\qquad
  f_t'(z)=\frac{f'(x_f)}{1+tf'(x_f)}.
\]
For each $t$ these formulas hold except at the finitely many chords
through vertices. For fixed interior $x_g$, the equation for $z$
shows that the lower endpoint passes any given vertex at most once.
The positive function $P_t(x_g)$ is therefore piecewise smooth in
$t$, and $|\partial_t\log P_t(x_g)|=|f_t'(z)|$ is uniformly bounded
where defined, even as the chord shrinks to a point. It follows that
$P_t^q$ and $P_t\log P_t$ have uniformly bounded difference quotients
in $t$, since $u^q$ and $u(1+|\log u|)$ are bounded for bounded
positive $u$. This justifies the differentiations below.

We now evaluate $I_t$ and $J_t$ from
Section~\ref{sec:second-variation}. Since $g_t-f_t=|K|p_t$ and
$p_t$ vanishes at both endpoints, every continuous $\psi$ on
$[0,\infty)$ satisfies
\[
  \int\psi(p_t)(g_t'-f_t')=|K|\int\psi(p_t)p_t'=0.
\]
Taking $\psi(u)=u^q$ and using $m_t=(g_t+f_t)/2$, we can replace
$m_t'$ by either boundary slope in $J_t$. Using the upper slope
and changing variables from $z$ to $x_g$, we get
\[
  \begin{aligned}
    I_t&=\int_{-R}^R P_t(x_g)^q(1+tg'(x_g))\dd x_g,\\
    J_t&=\int_{-R}^R P_t(x_g)^qg'(x_g)\dd x_g.
  \end{aligned}
\]
Differentiating and changing back to $z$ gives
\[
  \frac{\rmd I_t}{\rmd t}
  =\int p_t^q(g_t'-qf_t')=(1-q)J_t,\qquad
  \frac{\rmd J_t}{\rmd t}=-q\int p_t^qg_t'f_t'.
\]
For $q\ne1$ it follows that $(\log\N_q)'(t)=J_t/I_t$. At $q=1$
the same change of variables gives
\[
  \frac{\rmd}{\rmd t}\int p_t\log p_t
  =\int p_t\log p_t(g_t'-f_t')-\int p_tf_t'=-J_t,
\]
so the formula also holds for $q=1$. At $t=0$ we have
\[
  \dot J/I=-q\E_w[g'f'],\qquad J/I=\E_w g'=\E_w f'.
\]
Substituting in \eqref{eq:quotient} proves \eqref{eq:polygon-variation}.

\subsection{Eliminating the chord midpoints}

The upper slope decreases and the lower slope increases, so their
covariance is nonpositive. Central symmetry lets us bound its
magnitude from below. At points of differentiability $0<s<r<R$,
concavity of $g$ and convexity of $f$ give
\[
  m'(s)+\ell'(s)\ge m'(r)+\ell'(r),\qquad
  m'(s)-\ell'(s)\le m'(r)-\ell'(r).
\]
Together these say $|m'(s)-m'(r)|\le\ell'(s)-\ell'(r)$. Now
$|\ell'|=-\ell'$ is nondecreasing on $(0,R)$, and both $m'$ and
$|\ell'|$ are even. Thus
\[
  |m'(s)-m'(r)|
  \le\big||\ell'(s)|-|\ell'(r)|\big|
\]
almost everywhere on $(-R,R)^2$. Squaring and averaging against
$w(s)w(r)$ gives $\Var_w(m')\le\Var_w(|\ell'|)$. Substitution in
\eqref{eq:polygon-variation} yields
\begin{equation}
  \label{eq:chord-variation}
  \frac{\N_q''(0)}{q\N_q(0)}
  \ge\big(\E_w|\ell'|\big)^2
  =\frac{1}{(1+q)^2A_q^2},\qquad A_q=\int_0^R\ell^q,
\end{equation}
since $\int_0^R\ell^q(-\ell')=1/(1+q)$. For the sheared square
$(Z,Y)=(U+\tau V,V)$ of Section~\ref{sec:square}, $0<\tau<1$,
the upper endpoint $m+\ell$ equals $1$ on the positive half of the
support. Thus $m'=|\ell'|$ there and equality holds throughout.

\subsection{The covariance determinant}
\label{sec:covariance-determinant}

Let $\Sigma$ be the covariance matrix of $(Z,Y)$. To compare
\eqref{eq:chord-variation} with $\sigma''(0)$, we use the planar
bound $\det\Sigma\le|K|^2/144$ of
Meckes~\cite[Corollary~2.10(1)]{Meckes}. We recall its short proof
for polygons, using the vertex motion of~\cite[Theorem~2.9]{Meckes}.

If $K$ has at least six vertices, choose consecutive vertices $A,B,C$.
Move $B$ parallel to $AC$, moving $-B$ symmetrically and fixing the
other vertices. In each direction stop at the first collinearity of
three consecutive vertices. Only the triangle $ABC$ and its reflection
change. Their heights over the fixed bases are constant, so the
polygon keeps its area. The fixed vertices include $\pm A,\pm C$,
whose convex hull contains a disk of some radius $\rho>0$ about the
origin. While the polygon remains convex, it contains the triangle
with apex at the moving vertex $B_t$ and base a diameter of this disk
perpendicular to $B_t$. Thus $|K|\ge\rho|B_t|$, so the motion is
bounded in both directions.

Rotate coordinates to make $AC$ vertical. This leaves $\det\Sigma$
unchanged. For a signed displacement $t$ of $B$, map each triangle
affinely to its new position and fix the remaining points of $K$.
This preserves area and sends a uniform point
$(\widehat Z,\widehat Y)$ in the rotated coordinates to
$(\widehat Z,\widehat Y+tD_B)$. Here $D_B$ is the barycentric
coordinate of $B$ on $ABC$, the negative of the corresponding
coordinate on its reflection, and $0$ elsewhere. Thus $D_B$ is the
same for all $t$. The covariance determinant
\[
  \Var\widehat Z\,\Var(\widehat Y+tD_B)
  -\Cov(\widehat Z,\widehat Y+tD_B)^2
\]
is convex in $t$, since the coefficient of $t^2$ is
$\Var\widehat Z\,\Var D_B-\Cov(\widehat Z,D_B)^2\ge0$. At one
endpoint of the motion the determinant is at least its original
value, and the polygon has lost at least two vertices. Repeating gives
a parallelogram. On a parallelogram $\det\Sigma/|K|^2=1/144$ by
affine invariance and the calculation for $[-1,1]^2$. This proves
the bound.

\subsection{Comparison with the square}

For $0<u<1$ let $\zeta(u)$ be the length of the \emph{superlevel set}
$\{0<r<R:\ell(r)>u\}$. This interval has left endpoint $0$, so
interpolating its right endpoints at two levels and using concavity
of $\ell$ shows that $\zeta$ is concave. It is nonincreasing and
piecewise affine. We use one-sided limits at $0$ and $1$. Integrating
first over $0<r<\zeta(u)$ gives
\begin{equation}
  \label{eq:superlevel-identities}
  \int_0^1\zeta=1,\qquad
  A_q=\int_0^1qu^{q-1}\zeta(u)\dd u,\qquad
  3\Var Z=\int_0^1\zeta(u)^3\dd u\ge1,
\end{equation}
where the last identity uses $\Var Z=\int_0^Rr^2\ell(r)\dd r$ and
the inequality is Jensen's. Since $|K|=4$, the determinant bound
gives $\det\Sigma\le1/9$. Thus by \eqref{eq:sigma-curvature}
\[
  \sigma''(0)=\frac{\det\Sigma}{(\Var Z)^{3/2}}
  \le\frac{1}{\sqrt3\,(3\Var Z)^{3/2}}.
\]
Since $p=\ell/2$ we have $A_q=(\N_q(0)/2)^{1-q}$, also at $q=1$.
Consequently \eqref{eq:chord-variation} gives
\begin{equation}
  \label{eq:planar-curvature}
  \frac{\N_q''(0)}{\sigma''(0)}
  \ge\frac{2\sqrt3\,q}{(1+q)^2}(3\Var Z)^{3/2}
     \left(\frac{\N_q(0)}2\right)^{2q-1}.
\end{equation}
For $Z=U+tV$ with $0\le t\le1$, $3\Var Z=1+t^2$, so the right
side is exactly $\Gamma_q(t)$.

For $q\ge1/2$, the bounds $3\Var Z\ge1$ and $\N_q(0)\ge2$ (since
$p\le1/2$) give $\Gamma_q(0)$ as the desired lower bound. For
$q<1/2$ the exponent $2q-1$ is negative. We therefore choose a
projection of the square with the \emph{same entropy} as $Z$ and
compare the variances. For the trapezoidal density in
Section~\ref{sec:square}, the corresponding length on the positive
half-line at height $u/2$ is
$\zeta_{\square,t}(u)=1+t(1-2u)$. The comparison holds for all
$0<q<1$, the range in which the weight $qu^{q-1}$ is decreasing.

\begin{lemma}
  \label{lem:square-comparison}
  Let $(Z,Y)$ be uniform on the normalized polygon of
  Section~\ref{sec:polygon-variation}, and let $(U,V)$ be uniform on
  $[-1,1]^2$. For $0<q<1$ put $t=(A_q-1)/\lambda_q$, with $A_q$
  and $\lambda_q$ as in \eqref{eq:chord-variation} and
  Section~\ref{sec:square}, respectively. Then $0\le t\le1$ and
  \[
    N_q(U+tV)=N_q(Z),\qquad \Var(U+tV)\le\Var Z.
  \]
\end{lemma}

\begin{proof}
Since $\ell^q\ge\ell$, we have $A_q\ge1$. The concave function
$\zeta(u)-2(1-u)$ has integral $0$ and is nonnegative at $1$. Thus
it can change sign only from negative to positive. Integrating it
against the decreasing weight $W(u)=qu^{q-1}$ therefore gives a
nonpositive result. By \eqref{eq:superlevel-identities},
\[
  A_q\le\int_0^12(1-u)W(u)\dd u=\frac{2}{1+q}=1+\lambda_q.
\]
This proves $0\le t\le1$. Since
$\int_0^1W(u)(1-2u)\dd u=\lambda_q$, the function
$\chi=\zeta-\zeta_{\square,t}$ satisfies
\[
  \int_0^1\chi=\int_0^1W\chi=0.
\]
By \eqref{eq:superlevel-identities} and \eqref{eq:trapezoid}, the
second identity gives $N_q(Z)=N_q(U+tV)$. To compare variances, note
that $\int_0^1\zeta_{\square,t}^3=1+t^2$. The tangent inequality for
$s\mapsto s^3$ at $s=\zeta_{\square,t}(u)$ gives
\[
  3\Var Z-(1+t^2)\ge\int_0^1 3\zeta_{\square,t}^2\chi.
\]

To use the concavity of $\chi$, we integrate twice by parts.
Since $\chi$ and $W\chi$ both integrate to $0$, we may subtract
any linear combination of $1$ and $W$ from $3\zeta_{\square,t}^2$.
We choose the coefficients so that the resulting function has
integral and first moment $0$. Define $\Phi$ on $[0,1]$ by
integrating twice from $0$, with
\[
  \Phi''=3\zeta_{\square,t}^2-(3+t^2)
         -\frac{2t}{\lambda_q}(W-1),\qquad
  \Phi(0)=\Phi'(0)=0.
\]
The singularity of $W$ at $0$ is integrable, so $\Phi'$ is
absolutely continuous. Since $\int_0^1W=1$ and
$\int_0^1 3\zeta_{\square,t}^2=3+t^2$, we have $\Phi'(1)=0$.
For the first moments, we compute
\[
  \begin{aligned}
    \int_0^1u(W(u)-1)\dd u&=-\lambda_q/2,\\
    \int_0^1(u-1/2)\,3\zeta_{\square,t}(u)^2\dd u&=-t.
  \end{aligned}
\]
Thus $\int_0^1u\Phi''(u)\dd u=0$ and hence $\Phi(1)=0$.

Integrating twice gives, for $0<x\le1$,
\[
  \Phi(x)=\int_0^x(x-u)\Phi''(u)\dd u
  =tx^2\left(2(1-x)+t(1-x)^2
             -2\frac{x^{q-1}-1}{1-q}\right).
\]
Taylor's formula at $1$ gives
\[
  \frac{x^{q-1}-1}{1-q}
  \ge(1-x)+\frac{2-q}{2}(1-x)^2.
\]
Hence $\Phi\le0$ since $t\le1<2-q$. As $\chi$ is concave and
piecewise affine, integration by parts on its affine pieces yields
\[
  \int_0^1 3\zeta_{\square,t}^2\chi
  =\int_0^1\Phi''\chi
  =\sum_u\Phi(u)\big(\chi'_+(u)-\chi'_-(u)\big)\ge0.
\]
The sum is over the interior breakpoints, with $\chi'_+$ and
$\chi'_-$ the right and left derivatives. Each slope jump is
nonpositive, as is $\Phi$. We have proved
$3\Var Z\ge1+t^2=3\Var(U+tV)$, as desired.
\end{proof}

For $0<q<1/2$ choose $t$ as in Lemma~\ref{lem:square-comparison}.
The entropy factor in \eqref{eq:planar-curvature} is then the same for
the two laws, while $3\Var Z\ge1+t^2$. We conclude that
$\N_q''(0)/\sigma''(0)\ge\Gamma_q(t)\ge\Gamma_q(t_q)$.
Together with the case $q\ge1/2$, this proves the curvature bound
away from edge normals at every finite positive order.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:planar-constant}]
Let $\bX$ be uniform on an origin-symmetric convex polygon.
For linearly independent $\bu,\bv$, put $\bu_s=(1-s)\bu+s\bv$.
Each edge is perpendicular to $\bu_s$ for at most one $s$, so there
are only finitely many exceptional parameters.

For any other $s$, the pair
\[
  (Z,Y)=\big(\langle\bu_s,\bX\rangle,
             \langle\bv-\bu,\bX\rangle\big)
\]
is uniform on a polygon with no vertical edge, since the linear map
is invertible and $\bu_s$ is not an edge normal. As
$\langle\bu_{s+t},\bX\rangle=Z+tY$, the curvature bound gives
convexity of
\[
  s\longmapsto
  N_{q,\bX}(\bu_s)-\Gamma_q(t_q)\sigma_{\bX}(\bu_s)
\]
between exceptional parameters. At each exception the left derivative
is at most the right derivative, since $N_{q,\bX}$ is convex by
Theorem~\ref{thm:main} and $\sigma_{\bX}$ is smooth off the origin.
Thus convexity holds on the whole segment. The midpoint inequality
gives \eqref{eq:deficit} with the claimed constant, and continuity
covers collinear pairs.

Finally, approximate an origin-symmetric planar convex body from
within by increasing origin-symmetric polygons with dense union.
The uniform densities converge in $L^1$. In each unit direction the
marginals have common bounded support and uniformly bounded
densities, since the chord lengths are bounded by the diameter and
the areas are bounded away from $0$. Entropies and variances
therefore converge as in Proposition~\ref{prop:curvature-criterion}.
Thus $\Gamma_q(t_q)$ works for all centrally symmetric planar convex
bodies. Since the matching upper bound came from the square alone,
this proves both \eqref{eq:planar-constant} and the assertion about
the square in Theorem~\ref{thm:optimal-order}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:optimal-order}]
For $q\ge1/2$ the minimum is $\Gamma_q(0)=2\sqrt3\,q/(1+q)^2$.
For $q<1/2$, the density bound and support length give
$1\le N_q(U+tV)/2\le2$ on $[0,1]$. Hence in this range as well
$\min_t\Gamma_q(t)\asymp q/(1+q)^2$, as required.
\end{proof}

\section{Symmetry and the form of the inequality}
\label{sec:symmetry}

\subsection{Planar uniform laws}

For planar uniform laws the norm assertion at finite positive orders
holds without symmetry. To see this, let $K$ be a planar convex body.
Gardner and Zhang~\cite{GZ} defined the \emph{radial mean body} $R_sK$.
Its radius in a given direction is the power mean of order $s$ of the
distance from a uniform point of $K$ to the boundary in that direction.
Gardner and Giannopoulos~\cite[Section~5]{GG} related this mean to
the one defining $\mathcal C_s K$ as follows.

Fix a unit vector $\bu$ and let $\mathcal R$ denote rotation through
$\pi/2$ in the plane. The value of $\langle\bu,\bX\rangle$ specifies
the chord through $\bX$ parallel to $\mathcal R\bu$. Conditionally
on this value, $\bX$ is uniform on that chord. If the chord has
length $a$, the distance to the boundary in direction $\mathcal R\bu$
is therefore uniform on $[0,a]$ and has moment of order $s$ equal
to $a^s/(1+s)$ for $s>-1$. Averaging over
$\langle\bu,\bX\rangle$ gives
\[
  \rho_{\mathcal C_s K}(\bu)
  =(1+s)^{1/s}\rho_{R_s K}(\mathcal R\bu)
  \qquad(-1<s<\infty),
\]
with factor $e$ at $s=0$, since the conditional mean of the logarithm
of the distance is $\log a-1$. By \eqref{eq:cross-section-radius},
convexity of $R_sK$ therefore gives the norm assertion at order $1+s$.

Gardner and Zhang~\cite[Theorem~4.3]{GZ} proved convexity for $s>0$,
and $s=0$ follows by continuity. Haddad~\cite[Theorem~1]{Haddad}
settled $-1<s<0$ in the plane. Langharst~\cite{Langharst} extended
convexity of radial mean bodies in this range to all dimensions.
The relation above is specific to the plane, where hyperplane sections
are chords. The author~\cite[Theorems~1.1 and~3.2]{Kplanar} gave a
direct planar proof using the covariance identity
\eqref{eq:polygon-variation} and the upward jumps of the derivative
at edge normals.

\subsection{What fails without symmetry}

The proof of Theorem~\ref{thm:main} uses symmetry both to average over
centered intervals in Lemma~\ref{lem:weighted-variance} and to compare
opposite sections in Section~\ref{sec:parallel-sections}. We consider
separately the deficit bound and the norm assertion.

\emph{The deficit.}
Let $(Z,Y)$ be uniform on the triangle with vertices
$(0,0),(1,0),(0,1)$. For $0<t<1$ the density $p_t$ of $Z+tY$ is
$2z/t$ for $0<z<t$ and $2(1-z)/(1-t)$ for $t<z<1$. Thus
\[
  \int_{\R}p_t^q=\frac{2^q}{q+1},\qquad
  h(Z+tY)=\tfrac12-\log2.
\]
Hence $\N_q$ is constant on $(0,1)$ for every finite positive $q$.
For distinct $s,t$ in this interval the midpoint inequality is an
equality. Thus at $(1,s)$ and $(1,t)$ the triangle deficit vanishes
for the entropy norm and is positive for standard deviation. No
$c_q>0$ is possible without symmetry, even for planar uniform laws.
In fact, at each finite positive order the unit ball of the planar
entropy norm is a polygon precisely when the underlying body is a
triangle~\cite[Theorem~1.2]{Kplanar}.

\emph{The triangle inequality.}
For each $2<q<\infty$, take $s=q-1$ in \eqref{eq:cross-section-radius}.
The simplex examples of Gardner and
Giannopoulos~\cite[Theorem~5.7 and Corollary~5.8]{GG} show that the
triangle inequality can fail for a uniform law in some dimension
$n\ge4$. At $q=\infty$ the corresponding radius is the maximum
parallel section volume $\max_z A_{\bu}(z)$, since this is
$|K|/N_{\infty,\bX}(\bu)$. Brehm~\cite{Brehm} proved that this
\emph{maximal cross-section body} is nonconvex for the regular simplex
in every dimension $n\ge4$.

For nonuniform laws, a single planar example gives failure at every
$2<q\le\infty$. Take independent exponential variables $E_1,E_2$ of
mean $1$. Their joint density is log-concave on the positive
quadrant. Put $Z_t=(1+t)E_1+(1-t)E_2$. For $|t|<1$ and $z>0$,
convolution gives the density of $Z_t$ as
\[
  p_t(z)=\frac{e^{-z/(1+t)}-e^{-z/(1-t)}}{2t}\quad(t\ne0),
  \qquad p_0(z)=ze^{-z}.
\]
To differentiate at $t=0$, express the divided difference as an
average of the derivative of $s\mapsto e^{-z/s}$ on the interval
with endpoints $1-t$ and $1+t$. This gives, also at $t=0$,
\[
  p_t(z)=\frac12\int_{-1}^1
  \frac{z}{(1+tu)^2}e^{-z/(1+tu)}\dd u.
\]
For $|t|\le1/2$ the integrand and its first two derivatives in $t$
are bounded by a polynomial in $z$ times $e^{-2z/3}$. Thus for
$2<q<\infty$ we can differentiate $\int p_t^q$ twice. Writing dots
for derivatives in $t$ at $0$, we obtain
\[
  \dot p=0,\qquad \ddot p=p_0(2-2z+z^2/3).
\]
At $t=0$ the weight $w$ of Section~\ref{sec:second-variation} is
the gamma density with shape $q+1$ and rate $q$, since
$p_0(z)^q=z^qe^{-qz}$ for $z>0$. Its first two moments are $(q+1)/q$
and $(q+1)(q+2)/q^2$. Consequently
\[
  \frac{1}{N_q(Z_0)}
  \left.\frac{\rmd^2}{\rmd t^2}N_q(Z_t)\right|_{t=0}
  =\frac{q}{1-q}\,\E_w[2-2z+z^2/3]
  =\frac{2-q}{3q}<0.
\]
For $q=\infty$ use
$p_t(1)=e^{-1}(1+t^2/6+O(t^4))>\|p_0\|_\infty$ for small nonzero
$t$. Since $Z_0=(Z_t+Z_{-t})/2$, the inequality
$N_q(Z_t)=N_q(Z_{-t})<N_q(Z_0)$ for small nonzero $t$ contradicts
midpoint convexity in either case.

\subsection{Entropy along a segment}
\label{sec:entropy-segment}

Fix $0<q\le\infty$. Suppose $(X_0,X_1)$ has a centrally symmetric
log-concave density and $h_q(X_0)=h_q(X_1)$. Then
Theorem~\ref{thm:main} bounds $h_q((1-t)X_0+tX_1)$ above by this
common value for $0\le t\le1$. Li~\cite[Conjecture~3.2]{Li}
proposed that the entropy itself be convex in $t$. Even a centrally
symmetric Gaussian pair disproves this stronger assertion. Take
$X_0,X_1$ jointly Gaussian with standard normal marginals and
correlation $-1/2$. For every $0<q\le\infty$,
\[
  h_q((1-t)X_0+tX_1)
  =h_q(X_0)+\tfrac12\log\big(1-3t(1-t)\big).
\]
The second derivative at $t=0$ is $-3/2$. Thus the entropy is
strictly concave on an interval to the right of $0$, although its
exponential is convex.

For independent copies $X_0,X_1$ of a log-concave variable, Ball,
Nayar, and Tkocz~\cite[Conjecture~2]{BNT} asked a different question.
They conjectured that $h(\sqrt{1-t}\,X_0+\sqrt t\,X_1)$ is concave
in $t$. Luo~\cite{Luo} gives counterexamples even when the common
density is symmetric. In those examples an unequally weighted sum
has strictly greater entropy than the equally weighted sum, whereas
a concave function invariant under $t\mapsto1-t$ is maximal at
$t=1/2$.

\section{Further questions}
\label{sec:questions}

\subsection*{The Shannon constant}

For all sufficiently large $q$, Theorem~\ref{thm:optimal-order} gives
$C_q<C_{q,2}^{\unif}$. At $q=1$, does the square give the
best constant even among all centrally symmetric log-concave laws?
By Theorem~\ref{thm:planar-constant}, the question is whether
\[
  C_1=\frac{\sqrt3}{2}.
\]

\subsection*{Removing symmetry}

Li's theorem gives subadditivity for arbitrary log-concave densities
at $q=2$, while the exponential example gives failure for $q>2$.
For which $0<q<2$ does subadditivity hold for every log-concave law?
In particular, does \eqref{eq:bnt} hold without symmetry?
For the uniform law on a convex body $K$, \eqref{eq:cross-section-radius}
identifies the question at each such $q$ with convexity of
$\mathcal C_{q-1}K$. Convexity throughout $-1<s<1$ was suggested
in~\cite[Section~5]{GG} and discussed in~\cite{LMZ}.

There is a separate question for $n=3$. Gardner and
Giannopoulos~\cite[following Corollary~5.8]{GG} conjectured convexity
of $\mathcal C_s K$ for every $s>-1$ in this dimension, without any
symmetry assumption. At the limiting order $s=\infty$ the maximal
cross-section body is convex by Meyer~\cite{Meyer}. For a tetrahedron
it is a parallelepiped by Makai and Martini~\cite{MakaiMartini}.

\subsection*{Weaker concavity hypotheses}

Madiman, Melbourne, and Xu~\cite[Conjecture~3.22]{MMX} and
Li~\cite[Conjecture~3.4]{Li} also consider centrally symmetric laws
beyond the log-concave case. For example, let $F$ be an even
probability density on $\R^n$ with convex support such that
$F^{-\alpha}$ is convex on its positive set for some
$0<\alpha\le1/n$. For which orders does the triangle inequality hold
when all the projected entropies are finite?

\section*{Acknowledgments}

I thank the Technological Innovation, Entrepreneurship, and Strategic
Management (TIES) Group at the MIT Sloan School of Management for
their hospitality during my visit.

\section*{Use of generative AI}

I used LLMs to assist with exploration, computations, analysis, and
synthesis in the preparation of this article, principally
GPT-6.$\{\text{2},\text{3}\}$ Astra, Claude Opus 5.5, and Gemini 4 Neon
(all accessed in part via Poe with the support of Quora, where I am an
advisor). In particular, GPT-6.3 Astra suggested the key architecture of
second-variation approach used here, building off of prior manual,
computational, and LLM-assisted explorations. The choice of
problem, high-level methods, and the final written form are my own; and
of course any errors remain my responsibility.

\end{document}